\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=29mm,right=29mm,top=28mm,bottom=28mm,headheight=14pt,headsep=13pt,footskip=26pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{22,57,79}
\definecolor{link}{RGB}{24,78,100}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Two Trials Certify a Binary Recorder, but No Uniform Horizon Certifies Three Reports},pdfauthor={Amos J. Maley},pdfsubject={Finite statistical experiments with history-dependent null laws},pdfkeywords={testing, quantization, power, rectangular null, comparison of experiments}}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .6ex minus .4ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .5ex minus .3ex}{.8ex}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}

\newcommand{\C}{\mathcal C}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\E}{\mathbb E}
\newcommand{\bit}{\operatorname{Ber}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\dist}{\operatorname{dist}_{\rm TV}}
\newcommand{\one}{\mathbf 1}
\newcommand{\pos}[1]{\bigl[#1\bigr]_+}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.1em #1}}
\newcommand{\raw}{V_n^{\ast}}
\newcommand{\dd}{\delta}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Two Trials Certify a Binary Recorder,\\[4pt]
but No Uniform Horizon Certifies Three Reports\par}
\vspace{6pt}
{\normalsize\itshape Power loss, redesign and the cost of reusing one bit\par}
\vspace{8pt}
{\large Amos J. Maley\par}
\vspace{4pt}
December 2026
\end{center}
\vspace{3pt}
\begin{list}{}{\leftmargin=1.2em\rightmargin=1.2em}
\item\small
\textbf{Abstract.} A recorder maps each observation to a short report before the analyst chooses a test. With independent, identically distributed signal draws and a null law chosen after every raw history, we ask when the reports preserve optimal power. For a bit with maximal null hit rate $r$ and signal rate $p$, $0<r<p<1$, one comparison at two trials and size $r$ suffices. We give sharp quantitative bounds in terms of a reconstruction distance. For three reports, agreement of every power curve through any prescribed cutoff can precede strict loss at every sufficiently large length, uniformly on compact interior significance bands, even after redesign. We bound the delay and the absolute loss separately. For a fixed positive simple pair, exact service by one common bit is determined by pairs of tasks. Approximate service admits a uniform H\"older bound, while a linear bound can fail.

\end{list}
\normalsize

\section{The certification question}\label{intro}
A detector records a short report for each event. Years of reports may outlive the test that motivated them. Suppose one can compare the best test on the reports with the best test on the original readings. How many lengths must agree before the recorder can be trusted at every length and every significance level?

With a simple positive null and signal, the entire one-trial power curve already settles the question. Equality forces the likelihood ratio to be constant among readings capable of giving the same report. Products then preserve the likelihood ratio at every length. A composite null changes the argument. Different points of the optimal power curve may require different null witnesses. When the null can respond to earlier readings, the witness may also change from one branch of the experiment to another.

The distinction between two and three reports is particularly clear in this setting. For a bit, a single null rate maximizes the size of every increasing test. At two trials and that rate as size, the test can divide its boundary probability between two orders of a mixed pair. We use this freedom to measure an obstruction to reconstructing the raw experiment. With three reports, two changes in the conditional null law can favor opposite ends of the order. We construct a perturbation whose effect on the value of separating two readings is hidden through any prescribed number of trials.

\subsection{What is being compared}
You~\cite{You} develops the per-trial recording problem, including randomization, general null histories and the minimum alphabet for a specified test. Section G3 of that work already contains the qualitative interior-bit criterion under its hypotheses. In its finite model $P$ is positive and outside a compact convex null set containing a full-support law. In the partially used count argument take $n=2$, boundary count one, and randomization $1/2$. The size is exactly the maximal null hit rate. Exactness forces a deterministic bit on the signal support and the two-group law of (G2.1). Our binary result gives an explicit stability estimate, optimizes the allocation between the two mixed orders, proves sharpness statements, and treats support and endpoint cases.

The order of the quantifiers matters. In G4, You analyzes a four-reading experiment and a three-group projection by a recursion on supporting prices. G5 already gives arbitrarily delayed failure at fixed significance, including large later losses after optimization over bits, and incompatible exact bits at lengths one and three. Our construction requires agreement at \emph{every} significance through the chosen cutoff. One signal, pooling map and first null endpoint serve all cutoffs. The second endpoint is chosen once per experiment. We then allow a different memoryless three-report writer for each length and level. The eventual loss persists under this freedom, although its largest absolute value at size $5\%$ tends to zero as the cutoff grows.

These questions lead to a second design problem. An analyst who knows the length and size before data collection may choose a different bit for each task. An archive must serve the tasks with one bit. For a positive simple pair we show that a failure of exact service always has a witness involving at most two tasks. We then bound the effect of replacing exact agreement by a tolerance, uniformly over arbitrarily large lengths and arbitrarily small levels.

The decision-theoretic background is the comparison of experiments by randomization~\cite{Blackwell,LeCam,Renes,Wang}. Our criterion addresses one family of robust testing values. It need not preserve decisions about the identity of the null law. The operational question in Section~\ref{storage} also draws on arithmetic tensor geometry (ATG). In the retained-record model~\cite{Records}, one must both store enough distinctions and implement the requested lookups under a common read interface. We impose a specific linear interface for testing and compute its cost under the same rules on both sides of the comparison.

\section{Experiments and power}\label{model}
Let $\X$ be a finite alphabet, $P$ a probability law on $\X$ and $\C$ a nonempty compact convex subset of its probability simplex. Write $Qf=\sum_xQ(x)f(x)$. At length $n\ge1$ the signal is $P^{\otimes n}$. A null policy $\pi$ assigns $Q_{t,x^{t-1}}\in\C$ at time $t$ after each raw history $x^{t-1}$. Its path law is
\[
 Q_\pi(x^n)=\prod_{t=1}^n Q_{t,x^{t-1}}(x_t).
\]
All such policies are admitted, including every constant choice. This is the rectangular null assumption. Choices can depend on the entire raw past. The null has no access to private recorder or decision coins.

A recorder is a fixed stochastic matrix $W(y\mid x)$ on a finite report alphabet $\Y$. Each use has fresh independent randomness, with no state, feedback or shared seed. Conditional on the raw word, reports have law $W^{\otimes n}$. A reader is a function $\phi:\Y^n\to[0,1]$ giving the probability of rejection. It knows $n$ and the allowed size $\alpha\in[0,1]$, and sees the ordered reports. Write $\psi=W^{\otimes n}\phi$ for its conditional rejection probability on raw words. Define
\begin{equation}\label{values}
 V_n(\alpha;W)=\max_{\phi:\sup_\pi Q_\pi\psi\le\alpha}
       P^{\otimes n}\psi,\quad
 \raw(\alpha)=V_n(\alpha;I),\quad
 \Delta_n(\alpha)=\raw(\alpha)-V_n(\alpha;W).
\end{equation}
Here $I$ retains the reading. The maxima exist by compactness and $\Delta_n\ge0$ by simulation. Exactness means $\Delta_n(\alpha)=0$. A power curve, or ROC, varies $\alpha$ over the full unit interval. Each task has its own size constraint. Selecting a task from the realized data would require separate error control.

\subsection{The bit experiment}
Put $w(x)=W(1\mid x)$ and
\[
 \ell=\min_{Q\in\C}Qw,\qquad r=\max_{Q\in\C}Qw,\qquad p=Pw.
\]
If $p<\ell$, exchange the names of the reports and recompute the rates.
Let $B_{n,\alpha}(p,r)$ denote the power of the randomized upper-tail count test of size $\alpha$ under $\bit(r)^{\otimes n}$ against $\bit(p)^{\otimes n}$ when $p>r$. It rejects above an integer count, randomizing at that count to spend the available size. Include all signal-favorable zero-null outcomes.

\begin{lem}[Count reduction, cf.\ You G3]\label{count}
If $p\in[\ell,r]$, then $V_n(\alpha;W)=\alpha$. If $p>r$, then $V_n(\alpha;W)=B_{n,\alpha}(p,r)$.
\end{lem}
\begin{proof}
In the first case a constant law matches the signal reports, and a constant decision attains size. In the second, a constant maximizing law produces independent $\bit(r)$ reports. The Neyman--Pearson lemma~\cite{NP} gives the upper bound for this particular null. Given any report history of positive probability under any policy, the next hit probability averages conditional raw rates bounded by $r$. Coupling successively with independent uniforms bounds the count by an independent $\bit(r)$ count. The increasing rule therefore controls every policy.
\end{proof}

For $0<r<p<1$ the one-trial bit curve is
\begin{equation}\label{g}
 g(s)=p\min(1,s/r)+(1-p)\max(0,(s-r)/(1-r)).
\end{equation}
At two trials the size $r$ lies halfway between the masses of the tails with thresholds two and one. Thus $B_{2,r}(p,r)=p$. Any split of unit rejection probability between the two mixed orders, with rejection on $11$ and acceptance on $00$, has these same size and power under the independent witnesses and is increasing in both bits.

\section{A quantitative two-trial certificate}\label{binary}
Assume $0<r<p<1$. From a hit or a miss reconstruct a reading using its conditional distribution under the signal,
\begin{equation}\label{T}
 T_1(x)=P(x)w(x)/p,\qquad T_0(x)=P(x)(1-w(x))/(1-p).
\end{equation}
The reconstruction $T$ sends $\bit(p)$ to $P$. At the worst null rate it gives
\[
 R=rT_1+(1-r)T_0,\qquad d=\min_{Q\in\C}\TV(R,Q),\qquad
 \TV(R,Q)=\tfrac12\sum_x|R(x)-Q(x)|.
\]
Finite-dimensional minimax applied to $(R-Q)f$ gives
\begin{equation}\label{witness}
 d=\max_{0\le f\le1}\{Rf-\max_{Q\in\C}Qf\}.
\end{equation}
Choose any maximizing $f$. Set $m=\max_{Q\in\C}Qf$ and $M=\max\{r,1-r,m,1-m\}$.

\begin{theorem}[Two trials]\label{two}
No positivity assumption on individual raw probabilities is needed. For the fixed bit just defined,
\begin{align}
 p(1-p)d &\le \frac{p(1-p)}{M}\,d\le\Delta_2(r)=V_2^\ast(r)-p,\label{low}\\
 \Delta_n(\alpha)&\le 1-\{1-g(d)\}^n
       \qquad(n\ge1,\ 0\le\alpha\le1).\label{up}
\end{align}
In particular, exactness at two trials and level $r$ is equivalent to $R\in\C$, and each is equivalent to exactness at every length and level. In this case $w$ is deterministic $P$-almost surely.
\end{theorem}

\begin{proof}
Write $H=f-m$, so that $-m\le H\le1-m$, $QH\le0$ for every admissible $Q$ and $RH=d$.
Set
\[
 a=\frac{r(1-r)}{M},\qquad
 \rho=\max\left\{\frac{am}{1-r},\frac{a(1-m)}r\right\}.
\]
Then $1-\rho=\max\{a(1-m)/(1-r),am/r\}$. Indeed the sum of the two maxima is the largest of four sums, equal to $aM/[r(1-r)]$. This also gives the largest $a$ compatible with both bounds on the mixed orders below for the full range $[-m,1-m]$.

A raw test simulates two reports. Using the first reading $x$, it rejects with the following probabilities.
\begin{equation}\label{split}
 \begin{array}{ccccc}
 \toprule
 \text{reports}&00&10&01&11\\ \midrule
 \text{probability}&0&\displaystyle\rho+\frac{aH(x)}{1-r}
    &\displaystyle 1-\rho+\frac{aH(x)}r&1\\ \bottomrule
 \end{array}
\end{equation}
Both mixed entries lie in $[0,1]$. For either first report the test increases in the second. Conditional on the first reading, the next hit rate is at most $r$ even when the next raw law depends on $x$. Replacing that rate by $r$ and averaging over the first simulated bit bounds conditional rejection by
\[
 w(x)\{r+(1-r)\rho+aH(x)\}+(1-w(x))\{r(1-\rho)+aH(x)\}
 =r(1-\rho)+\rho w(x)+aH(x).
\]
Integration against any first law gives size at most $r$. Under the signal the unperturbed split has power $p$, and the gain is
\[
 a\E_P\!\left[H\left(\frac{(1-p)w}{1-r}+\frac{p(1-w)}r\right)\right]
   =\frac{ap(1-p)}{r(1-r)}RH.
\]
This proves \eqref{low}.

For \eqref{up} choose a nearest $Q^\ast\in\C$. A maximal coupling sends $R$ to $Q^\ast$ through a kernel $L$ with $Re=d$, where $e(x)=1-L(x,x)$. One can keep the common mass $\min(R(x),Q^\ast(x))$ on the diagonal and couple the disjoint remainders arbitrarily. The one-bit test $Te$ has size $d$ under $\bit(r)$, so $Pe\le g(d)$.

Reconstruct each reading with $TL$. Under independent $\bit(r)$ inputs the resulting law is $(Q^\ast)^{\otimes n}$. Under independent $\bit(p)$ inputs it is $(PL)^{\otimes n}$. Coupling independently to $P^{\otimes n}$ changes at least one coordinate with probability $1-(1-Pe)^n$. Hence applying an optimal raw test to the reconstruction loses at most this much power. That simulated test is valid against the independent bit witness. Its power is bounded above by the optimal count power for the witness, which Lemma~\ref{count} attains against \emph{all} histories. This last comparison avoids any need for $TL$ to reconstruct an admissible policy from every possible report law.

The equivalences follow by compactness. Finally,
\[
  d\ge Rw-r=\frac{p-r}{p(1-p)}\,\E_P[w(1-w)]
\]
by \eqref{witness}. Vanishing distance forces determinism on the signal support.
\end{proof}

In particular $\Delta_2(r)\le\varepsilon$ permits replacing $d$ in \eqref{up} by $\min\{1,\varepsilon/[p(1-p)]\}$. The estimate applies simultaneously to every level at each $n$. It can deteriorate as $n$ grows.

\subsection{Which comparison is certified?}\label{comparison}
For a simple pair, optimizing the signal simulation error subject to exact null simulation gives a one-sided comparison related to the largest vertical ROC gap~\cite[Proposition~6, (41a), $z=1$]{Renes}. The distance $d$ uses the \emph{specified} signal-conditional kernel \eqref{T} and varies the target null. For example, take $P=(4,3,1)/8$, $Q=(1,1,2)/4$ and report whether the first symbol occurred. Then $R=(4,9,3)/16$ and $d=5/16$. The largest one-step vertical gap is $7/8-2/3=5/24$, at size $1/2$, by comparison at the raw ROC knots.

For a closer comparison, view each pair $(P,Q)$ as an experiment with two states. Wang's order on sets of experiments~\cite[Appendix B.2, Theorem~5]{Wang} asks, in the reverse direction here, whether each report pair can be randomized into \emph{some} raw pair. The sets are compact and convex. For the interior bit this condition is exactly $d=0$. Indeed if a kernel $K$ maps $(\bit(p),\bit(r))$ to $(P,Q)$ with $Q\in\C$, the binary channel $KW$ fixes $p$ and sends $r$ to $Qw\le r$. Its rate map is $v\mapsto p+c(v-p)$ with $c\le1$. Thus $c=1$ and $KW$ is the identity. The signal joint law then forces $K=T$, whence $Q=R$. Conversely if $d=0$, a null rate $q\le r$ can first be moved to $r$ while fixing $p$ by mixing the identity with an independent $\bit(p)$ draw, using identity weight $(p-r)/(p-q)$. Follow this by $T$.

Preserving each indexed law with one inverse is stronger. Take $P=(3,3,2)/8$, $\C$ the segment between $(2,2,4)/8$ and $(3,1,4)/8$, and report membership in the first two symbols. Here $R$ is the first endpoint. Both endpoints give the same fair bit, so no reverse kernel can restore both separately. This distinction matters when using Blackwell comparison or Le Cam deficiency~\cite{Blackwell,LeCam} with an indexed parameter set.

\subsection{Sharpness at the diagnostic level}\label{sharp}
The next construction also proves that an entire one-trial power curve cannot in general replace the two-trial comparison.

\begin{prop}\label{lowerattain}
Fix $0<r<p<1$ and $0<m<1$. For every sufficiently small $d>0$ there is a positive four-reading experiment with two positive null extremes and a deterministic bit such that its one-trial curve is exact and
\[
 \Delta_2(r)=p(1-p)d/\max\{r,1-r,m,1-m\}.
\]
Here $m$ is the null mean of a maximizing witness in \eqref{witness}. In particular the best coefficient depending only on $r,p$ in a lower bound linear in $d$ is $p(1-p)$.
\end{prop}
\begin{proof}
Write $\mu_v=\bit(v)$, $u=m+d$, $r_1=r$, $r_0=1-r$. Observe $(B,S)$ with law $P=\mu_p\otimes\mu_u$ and report $B$. Then $R=\mu_r\otimes\mu_u$. Give $Q^b$ first-coordinate law $\mu_r$ and conditional probability $u$ of $S=1$ except when $B=b$, where it is $u-d/r_b$. Take $\C$ to be the segment joining $Q^0,Q^1$. For sufficiently small $d$ both laws are positive. Each moves mass $d$ from $S=1$ to $S=0$, so $f=S$ certifies the distance. For levels up to $r$, $Q^0$ agrees with the signal conditional on hits, and above $r$, $Q^1$ agrees conditional on misses. The hit likelihood ratios exceed the miss ratios in each comparison by continuity from $d=0$. The simple-pair bounds thus give exactly $g$ on both intervals.

To bound raw power at size $r$, use a policy with second law $Q^b$ after first bit $b$. Write $D$ for the resulting path law. For any $\lambda\ge0$ the elementary dual bound is
\begin{equation}\label{price}
 V_2^\ast(r)\le \lambda r+\sum_{x^2}\pos{P^{\otimes 2}(x^2)-\lambda D(x^2)} .
\end{equation}
Set $\kappa=p(1-p)/[r(1-r)]$ and $D_0=\mu_r\otimes\mu_m=(1-r)Q^0+rQ^1$. Use any applicable row in the following table.
\[
\begin{array}{ccc}
\toprule
\text{value of } M & \text{first law}&\lambda/\kappa\\
\midrule
1-m&D_0&(1-u)/(1-m)\\
m&D_0&u/m\\
r_b=\max(r,1-r)&Q^b&1\\
\bottomrule
\end{array}
\]
On $11$ and $00$ the residual in \eqref{price} remains respectively positive and negative for small $d$. The rule using half of each mixed order has $D$-size $r$ and power $p$. Thus the excess of the right side of \eqref{price} over $p$ is half the absolute residual summed over mixed orders. If $v_i$ is the first conditional rate of $S$ given $B=i$, then on order $(i,1-i)$ that residual is
\[
 p(1-p)\{\mu_u(s_1)-(\lambda/\kappa)\mu_{v_i}(s_1)\}\mu_u(s_2).
\]
In the first two rows its absolute sum per order, divided by $p(1-p)$, equals $d/(1-m)$ and $d/m$, respectively. In the last row only order $(b,1-b)$ contributes, with normalized sum $2d/r_b$. This matches \eqref{low}. Taking $m\downarrow0$ with $d$ sufficiently small for each $m$ proves the uniform assertion by an infimum.
\end{proof}

\begin{prop}[Sharpness over levels]\label{upperattain}
For fixed $0<r<p<1$ and $0\le d\le1$, equality in \eqref{up} is possible at $\alpha=0$ for every $n$. For $0<d<1$ the same bound can be approached at each fixed $n$ with positive laws and levels tending to zero.
\end{prop}
\begin{proof}
Keep the bit $B$, use $Q=\bit(r)\otimes\delta_0$ (point mass at zero in the second coordinate), and set $P(B=1)=p$. Under $P$ give $S=1$ conditional probabilities
\[
 t_1=\min(1,d/r),\qquad t_0=\max(0,(d-r)/(1-r))
\]
given $B=1,0$ respectively. Their mean under $\bit(r)$ is $d$, giving exactly the stated distance. The bit has zero power at size zero. Rejecting if any $S=1$ gives raw power $1-(1-g(d))^n$.

For $0<d<1$ replace $t_i$ by $(1-\epsilon)t_i+\epsilon(1+d)/2$ and let the conditional null rate of $S$ be $c=\epsilon(1-d)/2$ in both groups, $0<\epsilon<1$. The two conditional differences are nonnegative with $\bit(r)$-mean $d$. The same event now has size $1-(1-c)^n$ and power tending to the previous bound. The bit power is at most $(p/r)^n$ times this size, which tends to zero.
\end{proof}

The upper sharpness statement takes a supremum over levels. The optimal upper bound at a prescribed positive level is a different problem.

\subsection{Endpoints}\label{endpoint}
The interior restriction is essential for the single comparison at $(2,r)$. The following criteria give the remaining cases after orientation. Let $D_1=\sup_\alpha\Delta_1(\alpha)$.

\begin{prop}\label{end}
In each of the following cases exactness at all lengths and levels is equivalent to $D_1=0$.
\begin{align*}
 p\in[\ell,r]\colon\quad &D_1=\dist(P,\C),\\
 r=0<p<1\colon\quad &D_1=(1-p)\dist(T_0,\C),\\
 0<r<p=1\colon\quad &D_1=\frac1r\min_{Q\in\C}\sum_x [rP(x)-Q(x)]_+,\\
 r=0,\ p=1\colon\quad &D_1=0.
\end{align*}
\end{prop}
\begin{proof}
For matched rates the reported power is $\alpha$. Maximizing $Pf-\sup_Q Qf$ gives the first formula by \eqref{witness} with $P$ in place of $R$. If $P\in\C$ a constant policy matches the raw signal at every length.

When $r=0<p<1$ all nulls report misses. A raw test can reject on a simulated hit and otherwise use a separating test for $T_0$. The bit power at level $\alpha$ is $p+(1-p)\alpha$, giving the stated lower bound. Conversely any raw test of that level has conditional signal power at most one on hits and at most $\alpha+\dist(T_0,\C)$ on misses. If $T_0\in\C$, use $T$ to reconstruct an admissible constant null and the exact signal.

For $p=1$ and $r>0$ the bit curve is $\min(1,\alpha/r)$. A positive advantage is possible only at size below $r$. Maximizing $Pf-\sup_Q Qf/r$ over $0\le f\le1$ therefore gives $D_1$, including zero via $f=0$. Minimax gives the displayed formula. It vanishes precisely when some $Q\in\C$ dominates $rP$ coordinatewise. Send a hit to $P$ and a miss to $(Q-rP)/(1-r)$. This reconstructs the signal and one admissible independent witness, so Lemma~\ref{count} gives all lengths as in Theorem~\ref{two}. Finally $r=0,p=1$ gives perfect separation.
\end{proof}

For instance, with signal concentrated on $x$, a null assigning $r,1-r$ to $y,z$ and a hit on $x,y$, the two-trial power at level $r$ is already one. The raw test can distinguish at size zero, while the bit cannot.

\section{Three reports can conceal a later loss}\label{three}
A report alphabet with one additional symbol changes what a finite check can establish. All terminating decimals in the construction denote rationals.

\begin{theorem}[No uniform cutoff]\label{delay}
Fix
\[
 P=(.15,.15,.45,.25),\qquad W(1)=W(2)=A,\quad W(3)=B,\quad W(4)=C
\]
where $W$ now denotes a deterministic map. For each integer $K\ge1$ put
\begin{equation}\label{parameters}
 \dd=\frac{.15^K}{1000(K+1)},\quad \beta=\frac{.003+\dd/4}{.45},
 \quad Q_s/P=(.5-.005s,.5-.015s,1+\beta s,1.6-\dd s).
\end{equation}
Division is coordinatewise. The null uses the entire segment $\C_K=\{Q_s:0\le s\le1\}$ after every history. Then
\begin{align*}
 &\Delta_n(\alpha)=0 &&(1\le n\le K,\ 0\le\alpha\le1),\\
 &\Delta_{1+\lceil4/\dd\rceil}(\alpha)>0 &&\text{for some }0<\alpha<1.
\end{align*}
Both extreme laws are strictly positive. The signal, recorder and $Q_0$ are common to all $K$. Only $Q_1$ varies with $K$, and both extremes remain fixed for every horizon of the resulting experiment.
\end{theorem}

The ratios have $P$-mean one. Under the signal the report probabilities are $(.30,.45,.25)$ and the projected null-to-signal ratios are
\begin{equation}\label{ratios}
 a_s=.5-.01s,\qquad b_s=1+\beta s,\qquad c_s=1.6-\dd s .
\end{equation}

The null maximizes the probability of $A$ at $s=0$ and of $\{A,B\}$ at $s=1$. Their smallest simultaneous shortfall is
\[
 \sigma=\min_s\max\{.003s,\dd(1-s)/4\}=\frac{.003\dd}{.012+\dd}.
\]
The raw probabilities stay uniformly positive even as $\sigma$ tends to zero. It is the conflict between cumulative probabilities that the parameter $\dd$ measures in this family.

\subsection{How long can agreement last?}
Allow $0<\dd\le .000075$ in \eqref{parameters}, keeping the displayed definition of $\beta$. Write
\[
 D_W(n,\alpha)=\Delta_n(\alpha),\qquad
 D_3(n,\alpha)=\raw(\alpha)-\max_{W':|\Y|\le3}V_n(\alpha;W').
\]
The first gap uses the displayed pooling map $W$. The maximum ranges over channels $W'$ with report alphabet $\Y$, including all stochastic channels of Section~\ref{model}. It is attained by compactness of the joint feasible set of channels and readers. In $D_3$ the channel may depend on $(n,\alpha)$, and the same channel is applied at every trial in that task. For $i=W,3$ put
\[
 T_i(\alpha)=\inf\{n\ge1:D_i(n,\alpha)>0\},\qquad
 T_i^{\rm curve}=\inf_{0<\alpha<1} T_i(\alpha).
\]
An empty infimum is infinite. We have $0\le D_3\le D_W$. If one asks for a single redesigned channel working at every level at a given length, the corresponding first failure lies between the two curve times.

\begin{theorem}[Delay, redesign and magnitude]\label{timing}
For the experiment above and each $i\in\{W,3\}$ the following statements hold.
\begin{enumerate}
\item All levels agree through $1+\lfloor .09/\sqrt{\dd}\rfloor$ trials. As $\dd\downarrow0$,
\[
 T_i^{\rm curve}=\Omega(\dd^{-2/3}),\qquad
 T_i^{\rm curve}\le 1+\lceil .50/\dd\rceil .
\]
At the displayed upper horizon a single interior level defeats every three-report channel.
\item For each fixed $\dd$ and compact $E\subset(0,1)$, $D_i(n,\alpha)>0$ for all sufficiently large $n$, uniformly for $\alpha\in E$. In particular
\[
 T_i(.05)=\Omega(\dd^{-2/3}),\qquad
 D_i(n,.05)>0\quad(n\ge\lceil18/\dd\rceil).
\]
\item Write $M_i=\sup_{n\ge1}D_i(n,.05)$. For some absolute constants $c,C>0$ and all sufficiently small $\dd$,
\begin{equation}\label{mag}
 \exp(-C/\dd)\ \le\ M_3\ \le\ M_W\ \le\ \exp(-c\dd^{-2/3}).
\end{equation}
\end{enumerate}
\end{theorem}
These are detection guarantees. The precise first failing lengths and the sharp orders remain open. The asymptotic statements also hold with $\sigma$ in place of $\dd$ since $\dd=.012\sigma/(.003-\sigma)$. The constants implicit in the stronger lower order are not evaluated here. The explicit bound already implies the early equalities in Theorem~\ref{delay}. For example it gives agreement through 11 trials for $K=1$ and through 283 for $K=4$. The corresponding guaranteed 5\% detections start at 240,000 and 177,777,778 trials. These figures follow from the bounds without simulating long experiments.

\subsection{The recursion and its equality condition}
Let $F_j(z)$ and $L_j(z)$ be the maximal power minus $z$ times worst size over all tests on $j$ raw readings and $j$ reports respectively, $z\ge0$. For example $F_j(z)=\sup_\alpha\{V_j^\ast(\alpha)-z\alpha\}$. These functions are decreasing in the weak sense, convex and piecewise affine with slopes in $[-1,0]$. Indeed the null path set is compact and convex. A mixture of path laws uses posterior mixtures of their conditional choices at each positive-probability prefix. The segment also makes the path set a polytope, since the probability of any event is separately affine in the choice at each node. The attainable power curves are concave polygons. Supporting lines recover them, for example $V_j^\ast(\alpha)=\inf_{z\ge0}\{F_j(z)+z\alpha\}$. Thus agreement for all $z$ is exactly agreement at every level.

For this deterministic projection, conditioning on the report history mixes admissible conditional laws. Conversely each report-history choice lifts to a raw policy using the projected prefix. The report family is therefore rectangular with ratios \eqref{ratios}. This converse need not hold for an arbitrary channel using private coins.

For the raw problem, minimax over tests and path laws gives
\[
 F_j(z)=\min_\pi\sum_{x^j}\pos{P^{\otimes j}(x^j)-zQ_\pi(x^j)}.
\]
The same identity holds on reports. At the first symbol, the continuation law can be chosen independently on each branch. Factoring out the first signal probability gives the recursion of the type in You, G4,
\begin{align}
 F_0(z)&=L_0(z)=(1-z)_+,\nonumber\\
 L_{j+1}(z)&=\min_{0\le s\le1}
 \{.30L_j(za_s)+.45L_j(zb_s)+.25L_j(zc_s)\}.\label{rec}
\end{align}
The raw recursion uses $F_j$ and replaces the first term by
\begin{equation}\label{rawsplit}
 .15F_j(z(.5-.005s))+.15F_j(z(.5-.015s)).
\end{equation}
Always $F_j\ge L_j$. By convexity, replacing $F_j$ by $L_j$ in \eqref{rawsplit} still gives at least the pooled term. If $F_j=L_j$, equality at the next multiplier follows whenever some minimizing $s$ in \eqref{rec} has $L_j$ affine between the two split arguments. Conversely, if the unique minimizer straddles a strict change of slope, compactness gives $F_{j+1}(z)>L_{j+1}(z)$ even if $F_j$ already exceeds $L_j$ elsewhere.

\subsection{Why the split stays hidden}\label{early}
Write $R=1.6$ and $G_j(w)=L_j(w)-1+w$. For orientation, let $h_j$ be the simple support under constant $Q_0$. Then
\begin{equation}\label{sandwich}
 h_j(z)-jz\dd/4\le L_j(z)\le F_j(z)\le h_j(z).
\end{equation}
The constant policy gives the upper bound. For the lower bound take its coordinatewise decreasing strict likelihood test. The two cumulative probabilities shift by $-.003s$ and $\dd s/4$. Multiplying these by the corresponding drops of a decreasing function valued in $[0,1]$ bounds the one-step increase in size by $\dd/4$. Replacing the conditionals backwards gives \eqref{sandwich}. Exact agreement requires more information about the slopes.

To propagate equality from $j$ to $j+1$ it suffices that $s=0$ minimizes \eqref{rec} or that the split stays on an affine part of $L_j$. The right derivative of the pooled objective at zero divided by $z>0$ is
\begin{equation}\label{slopebalance}
 .003\{G'_{j,+}(z)-G'_{j,-}(.5z)\}
 -\frac{\dd}{4}\{G'_{j,-}(Rz)-G'_{j,+}(z)\}.
\end{equation}
Two neighboring increments of slope compete. Appendix~\ref{app:onset} bounds the second by $O(j+j^3\dd)$ times the first where the comparison is needed and $j\dd$ is small. The proof compares monotone tests at nearby prices, then counts the words that can contribute to either increment. Rare words containing only $B$ and $C$ require a separate estimate. This yields the order $\dd^{-2/3}$. A simpler count gives the explicit square-root guarantee in Theorem~\ref{timing}.

\subsection{A price that exposes the split}\label{late}
For the reverse inequality take
\[
 j\ge\lceil .50/\dd\rceil,\qquad v=1.6-\dd,\qquad b=1+\beta,\qquad
 u=v^{-j},\qquad z=u/.49 .
\]
Abbreviate $G=G_j$. This convex function equals the minimum over projected null path laws $D$ of
$\sum_{y^j}[wD(y^j)-(PW)^{\otimes j}(y^j)]_+$, by subtracting the total signed mass. The bottom breakpoint can be located exactly. Every policy contributes at least $.25^j(wv^j-1)_+$ from $C^j$. Under the constant choice $s=1$ the largest ratio off $C^j$ is $bv^{j-1}$. Hence
\[
 G(w)=.25^j(wv^j-1)_+\qquad(0\le w\le uv/b).
\]
In particular $G$ has a strictly positive slope jump at $u$.

The affine terms sum to a constant in \eqref{rec}, so its minimizers are those of
\[
 J(s)=.30G(za_s)+.45G(zb_s)+.25G(zc_s).
\]
We bound two slopes of $G$ by counting paths near the bottom breakpoint. The simple estimates below use $0<\dd\le.001$, $1.59\le v<1.6$ and $1<b<1.01$.

At $2.4u$ the constant choice $s=1$ gives positive residuals only on $C^j$ and possibly on paths with one $B$ and otherwise $C$. Indeed $2.4<\min\{v/.49,(v/b)^2\}$. Since $1.8(2.4b/v-1)<1$, their contribution yields
\[
 G(2.4u)\le .25^j(1.4+j),\qquad
 G'_+(zb)\le (.25v)^j(5+4j).
\]
For the second bound use $zb<2.1u$ and the secant to $2.4u$.

In the other direction every path with exactly two $B$'s and otherwise $C$ has null-to-signal ratio at least $v^{j-2}$ under every policy. Convexity and $G(0)=0$ give
\begin{align*}
 G'_+(zv)&\ge G(zv)/(zv)\\
 &\ge (.25v)^j \binom{j}{2}(1.8)^2(1/v^2-.49/v)\\
 &\ge .13j(j-1)(.25v)^j .
\end{align*}
The coefficient after removing $j(j-1)$ is at least $1.62(1/1.6^2-.49/1.6)>.13$. Taking the derivative from the left at $s=1$ therefore gives
\begin{align*}
 J'_-(1)/z&=-.003G'_+(u)+(.003+\dd/4)G'_-(zb)-(\dd/4)G'_+(zv),\\
 \frac{J'_-(1)}{z(.25v)^j}
 &\le (.003+\dd/4)(5+4j)-.13(\dd/4)j(j-1)<0.
\end{align*}

After division by $j$ the last expression is at most
$.00302(4+5/6666)-.0325(.50-.000075)<-.004$.
The unique minimizer is $s=1$, at which $.485z<u<.495z$. More quantitatively, put
\[
 \lambda_m=10^{-13}(.25)^m .
\]
For $s<.99$, convexity gives $J(s)-J(1)\ge .01(.004)jz(.25v)^j>\lambda_{j+1}$. For $s\ge.99$ both split arguments are in the exact hinge range and straddle $u$. Each is at distance at least $.009u$ from $u$. The Jensen difference for the two terms with weights $.15$ is at least $.15(.009)(.25)^j$. Since $F_j\ge L_j$,
\begin{equation}\label{earlyprice}
 F_{j+1}(z)-L_{j+1}(z)\ge\lambda_{j+1}
 \qquad (j\ge\lceil .50/\dd\rceil,\ z=v^{-j}/.49).
\end{equation}
This proves the later inequality in Theorem~\ref{delay}, in particular at $j=\lceil4/\dd\rceil$. The price in \eqref{earlyprice} depends on length. To reach a specified significance we need more than one price.

\section{From supporting prices to fixed significance}\label{steering}
A loss at a single supporting price gives a level at which the reports lose power. To prove loss at a prescribed level we instead start from its raw supporting price and follow a path of conditional testing problems. This also handles a writer that is redesigned for that level.

\subsection{A price interval and continuation tests}
Let $t=v/b$ and define
\[
 H_j(x)=(.25)^{-j}G_j(xv^{-j}),\qquad
 \widehat H_j(x)=(.25)^{-j}\{F_j(xv^{-j})-1+xv^{-j}\}.
\]
In this scale the all-$C$ kink stays at $x=1$. The pooled recursion becomes
\begin{equation}\label{normalized}
 H_{j+1}(x)=\min_s\{1.2 H_j(xa_s/v)+1.8H_j(xb_s/v)+H_j(xc_s/v)\}.
\end{equation}
\begin{lem}[A band of strict separation]\label{band}
If $J\ge\lceil10/\dd\rceil+32$ and $12.6\le\log x\le13.8$, then
$\widehat H_J(x)-H_J(x)\ge10^{-13}$, or equivalently
$F_J(xv^{-J})-L_J(xv^{-J})\ge\lambda_J$.
\end{lem}
The proof in Appendix~\ref{app:band} counts words with a fixed number of middle reports. On an interval between successive powers of $t$ the derivative contribution of the $C$ branch eventually dominates that of $B$. Where this forces $s$ close to one, a whole interval of split prices is available. Convexity transfers a lower bound from any price inside it. A finite interval calculation then covers the stated band.

For a raw test $\psi$ write $S_j(z,\psi)=P^{\otimes j}\psi-z\sup_\pi Q_\pi\psi$ and call $F_j(z)-S_j(z,\psi)$ its support shortfall. If $z$ minimizes $F_n(z)+z\alpha$ and $\psi$ has size at most $\alpha$, then
\begin{equation}\label{shortfall}
 0\le F_n(z)-S_n(z,\psi)\le V_n^\ast(\alpha)-P^{\otimes n}\psi .
\end{equation}
Conversely, given a price one may take $\alpha$ to be the worst size of a raw support maximizer. That price is optimal at $\alpha$ by the supporting-line identity. For \eqref{earlyprice} this level is interior since $F_n(z)>L_n(z)\ge\max(0,1-z)$ excludes both endpoint decisions.

At any first law minimizing the raw recursion, the shortfall dominates the sum of child shortfalls weighted by their signal probabilities, with child price multiplied by $Q_s(i)/P(i)$. Indeed, fixing that first law can only increase the test's payoff, and the worst continuations are chosen separately on the raw branches. This is the continuation argument of You, G4, with the differences retained. After fixing a raw prefix, averaging the earlier private channel coins leaves a randomized reader of the remaining reports. Consequently, a lower bound on a continuation shortfall transfers to the original test multiplied by at least $.15$ per chosen step. We have used the raw recursion throughout, so the alternative writer can be stochastic.

\subsection{Reaching the band}
Let $z$ be a raw optimal price at level $\alpha\in(0,1)$. With $M=\sum_i Q_1(i)^2/P(i)<1.18$ we have
\begin{equation}\label{pricebracket}
 \frac{1-\alpha}{M^n}\le\frac{1-V_n^\ast(\alpha)}{1-\alpha}\le z\le\frac1\alpha .
\end{equation}
The first inequality follows from Cauchy--Schwarz applied to acceptance under the constant witness $Q_1$. The other two use the endpoint supporting inequalities. At remaining length $j$ write $y=\log(zv^j)$ with $z$ now the current price. Initially
\[
 n\log(v/M)+\log(1-\alpha)\le y\le n\log v+\log(1/\alpha).
\]
Choose a raw $A$ branch when $y\ge13.795$, and $C$ otherwise. A raw $A$ step subtracts between $1.163$ and $1.194$ from $y$. A $C$ step adds between zero and $.00005$. Thus the interval $[12.6,13.8]$ is invariant. Entry from above takes at most $1+\max(0,(n\log v+\log(1/\alpha)-13.795)/1.163)$ steps. The initial lower bound tends to infinity uniformly on a compact interior band of levels. The upper bound on entry time leaves a positive linear fraction of the trials. At $5\%$, $\log v<.471$ and $\log20<3$, so for $n\ge\lceil18/\dd\rceil$ the initial point is above the band and entry leaves at least
\[
 J=\lceil10/\dd\rceil+32
\]
trials. Continue to this $J$. Lemma~\ref{band} and \eqref{shortfall} give a power loss at least $.15^{n-J}\lambda_J$ for $W$.

\subsection{Why redesign cannot remove the loss}\label{guards}
Two further paths ending at a single trial constrain any three-name writer $W'$. One brings the log price into $[.10,.58]$, where the raw likelihood rule rejects exactly on $A$. The other reaches $[-.42,-.06]$, where it rejects on $A,B$. In either interval every raw null choice gives the same strict signs and every absolute residual $|P(i)-zQ_s(i)|$ exceeds $.005$.

For the prices in \eqref{pricebracket}, bring $\log z$ into $[-1.8,-.5]$ by choosing a raw $A$ above $-1$ and $C$ otherwise. This interval is invariant. Each upward step adds at least $.469$ and each downward step subtracts at least $.693$. Since $\log M<.166$, the bounds \eqref{pricebracket} leave at least nine trials for all sufficiently large $n$ uniformly on any compact interior band, and for every $n\ge\lceil18/\dd\rceil$ at $5\%$. Continue until nine trials remain. To reach either target $[l,r]$ after eight more steps, take $i$ raw $A$'s, $k$ letters $C$ and $8-i-k$ letters $B$. Their log increments per step belong respectively to $[-.724,-.693]$, $[.469,.471]$ and $[0,.007]$. For each target the intervals
\[
 [l+.724i-.469k,\ r+.693i-.471k-.007(8-i-k)]
\]
for $i=0,1$ and $0\le k\le 8-i$ cover $[-1.8,-.5]$. This finite union is checked in the supplement.

For \eqref{earlyprice} use $j=\lceil.50/\dd\rceil$, $n=j+1$ and $J=n$. Take $j-2$ letters $C$ first, and denote the resulting log price plus $2\log v$ by $w$. Then
\[
 .713<\log(1/.49)\le w\le \log(1/.49)+j\log(1.6/v)<1.027.
\]
For the first target take one $B$ and one $C$. For the second take two $B$'s when $w\le .850$ and a raw $A$ followed by $C$ otherwise. The increments above, subtracting $2\log v$, verify both targets.

Let $e$ be the maximum over raw letters in different groups $A,B,C$ of the row overlap
\[
 \sum_y\min\{W'(y\mid i),W'(y\mid k)\}.
\]
One terminal path requires opposite strict decisions on a maximizing pair. At the last trial the common sign rule attains raw support, and under a minimizing law the loss of any reported test is at least $.005e$ by summing its two opposite errors. Thus the original shortfall is at least $.005(.15)^{n-1}e$.

If $e<1/3$, select a most probable report for one representative of each group. These names must be distinct, since each selected probability is at least $1/3$. On a row from another group each such name has mass at most $e$. After relabeling, every row of $W'$ is within $2e$ in total variation of $W$. At the separated price of length $J$ the multiplier is below one in both constructions. Coupling the $J$ channel draws therefore changes a reader's support payoff by at most $4Je$, including its worst size term. The original shortfall is at least $.15^{n-J}(\lambda_J-4Je)$.

For $e\ge\lambda_J/(8J)$ use the one-trial argument, and otherwise use the last inequality. In either case \eqref{shortfall} gives
\begin{equation}\label{smallgap}
 D_3(n,\alpha)\ge 10^{-17}(.15)^n(.25)^J/J .
\end{equation}
The level for \eqref{earlyprice} is chosen from the raw support alone, before the comparison with any channel. For the fixed-level construction the bound holds at the original $\alpha$. This proves both upper bounds on first failure in Theorem~\ref{timing} and its uniform interior conclusion.

\subsection{The absolute size of the effect}\label{absolute}
A strictly positive loss at a long horizon can be difficult to detect in power values. The score $f=\log(Q_0/P)$ is observed by $W$. Its conditional null mean is
\[
 Q_s f=D+s\{.003\log2-(\dd/4)\log1.6\}\ge D,\qquad
 D=.15\log .5+.4\log1.6>0 .
\]
Its range has length $R_f=\log(3.2)$. Reject when the score sum is below $nD-R_f\sqrt{n\log(1/\alpha)/2}$. The conditional Hoeffding bound gives size at most $\alpha$ under all histories. Indeed the centered conditional exponential moment is bounded by $\exp(t^2R_f^2/8)$ at each step, so iteration gives the product bound. Under the signal the exponential of the sum has mean one. Markov's inequality bounds the miss probability.

There is also a bound for short lengths. Setting $\dd=0$ makes $Q_0$ maximize both cumulative probabilities. Its decreasing likelihood test based on the reports is valid by backward conditioning and achieves the full simple power. At positive $\dd$, couple each conditional law to its zero-perturbation counterpart with the same $s$. The stepwise distance is at most $\dd/4$, so the zero-perturbation test has size at most $\alpha+d_n$, where $d_n=1-(1-\dd/4)^n$. Multiply rejection probabilities by $\alpha/(\alpha+d_n)$. The simple $Q_0$ power still upper bounds raw power. Combining the bounds, for $0<\alpha<1$,
\begin{equation}\label{missbound}
 D_3(n,\alpha)\le D_W(n,\alpha)\le
 \min\left\{\frac{d_n}{\alpha+d_n},
 \exp\!\left[-nD+R_f\sqrt{n\log(1/\alpha)/2}\right]\right\}.
\end{equation}
At $5\%$ the gaps vanish through the initial range of order $\dd^{-2/3}$. Beyond it the exponential in \eqref{missbound} is at most $\exp(-nD/2)$ for sufficiently small $\dd$. Applying \eqref{smallgap} at $n=\lceil18/\dd\rceil$ proves the other side of \eqref{mag} and completes Theorem~\ref{timing}.\hfill$\square$

\subsection{What the initial agreement leaves undetermined}
The stronger setwise comparison of Section~\ref{comparison} already fails at one trial. Consider the projected pair at $s=1$. Its null-to-signal ratios lie in $[.49,v]$. Any randomization preserving the signal law $P$ on output has ratios in the same interval, since each is a conditional average under the signal. The fourth raw ratio forces $s=1$ to stay below or at $v$. The second raw ratio would then be $.485$, which is impossible. Thus equality of all the early testing curves is compatible with failure of a one-step comparison for general maxmin decision problems.

As a finite check, the supplement constructs complete piecewise affine functions for $K=1,2,3,4$. The common curves in the multiplier variable have $4,11,27,57$ positive breakpoints, respectively, at the last checked length $K$. This calculation uses no extrapolation to the later horizon.

\section{From certification to recorder design}\label{design}
The comparison between a prescribed map and a redesigned channel suggests a third benchmark. Suppose we have a finite list of tasks $h=(n_h,\alpha_h)$ for the same $P,\C$. Given at most $k$ reports, write $V_h^{(k)}=\max_{|\Y|\le k}V_{n_h}(\alpha_h;W)$. Joint feasibility of the channel and test is closed on a compact product, so this maximum exists. For a common recorder let $V_h(W)=V_{n_h}(\alpha_h;W)$ and $V_h^\ast=V_{n_h}^\ast(\alpha_h)$. Then
\begin{equation}\label{decomp}
 V_h^\ast-V_h(W)=
 \underbrace{V_h^\ast-V_h^{(k)}}_{\text{compression loss}}+
 \underbrace{V_h^{(k)}-V_h(W)}_{\text{reuse regret}} .
\end{equation}
This is a taskwise identity. Taking separate maxima and adding them generally gives only an upper bound on the worst total loss. All three powers use the same size constraint.

For a positive simple pair, exactness can be checked by tracking which raw words require opposite decisions and how the remaining size can be spent on tied words. Appendix~\ref{ties} gives a joint linear feasibility procedure after a change of representative writer. For a bit, even in a polyhedral rectangular null, an exact minimax calculation reduces to one variable. Let
\begin{equation}\label{front}
 U(x)=\max\{Pw:0\le w\le1,\ Qw\le x\ \text{for all } Q\in\C\}.
\end{equation}
By Lemma~\ref{count} the common design problem with task benchmarks $C_h$ reduces, after orientation, to minimizing
\[
 \max_h\{C_h-B_{n_h,\alpha_h}(U(x),x)\},\qquad 0\le x\le1,
\]
with the diagonal convention $B_{n,\alpha}(x,x)=\alpha$. Appendix~\ref{minimax} proves a finite search rule and gives its endpoint conventions. Choosing $C_h=V_h^\ast$ or $C_h=V_h^{(2)}$ distinguishes the two objectives.

\section{When one bit must serve a menu of tests}\label{reuse:section}

How large a subcollection of tasks can certify that one bit is inadequate?
We answer this question for a fixed, strictly positive simple pair $P,Q$.
The null and the signal each generate independent draws. A single stochastic
writer uses fresh private randomness on every trial, and each task has its
own unrestricted randomized reader. For a nonempty finite menu $\mathcal T$ put
\[
 E(\mathcal T)=\min_w\max_{h\in\mathcal T}
       \{V_h^\ast-V_h(w)\},
 \qquad
 E_2(\mathcal T)=
 \max_{\substack{\varnothing\ne\mathcal S\subseteq\mathcal T\\
                 |\mathcal S|\le 2}} E(\mathcal S).
\]
These are total losses in \eqref{decomp}. Even a singleton may incur
loss. We suppress $\mathcal T$ when it is fixed.

By \eqref{front} we can work on the upper likelihood-ratio frontier,
with null hit rate $x$ and signal hit rate $U(x)$. A canonical writer fills
classes in decreasing order of $P/Q$, using a common hit probability
within a partially filled class. With at most two distinct ratios,
recording their class gives $E=0$. Otherwise let $a$ be the $Q$-mass of the
highest class and $1-b$ that of the lowest class. We may restrict $x$ to
$I=[a,b]$. A frontier bit below $a$ is obtained by thinning hits at $a$,
and one above $b$ by thinning misses at $b$. Either operation can be performed
by the reader. Write $R_h(x)=V_h^\ast-B_{n_h,\alpha_h}(U(x),x)$ for the loss.
These functions are continuous on $I$.

\begin{theorem}[An obstruction of at most two tasks]\label{reuse:exact}
For a fixed positive simple pair, $E=0$ if and only if $E_2=0$.
With at least three likelihood ratios, the exact canonical rates in $I$
for one task at an interior level form an empty set or a singleton, with
one possible exception. The set is $\{a,b\}$ precisely when there are
three distinct ratios $\lambda_H>\lambda_M>\lambda_L$ and
\[
 n=2,\qquad \lambda_H\lambda_L=\lambda_M^2,\qquad
 \alpha=1-(1-a)^2=b^2 .
\]
\end{theorem}

\begin{proof}
By \eqref{npidentity}, an exact induced raw test must make the
likelihood-ratio decision on every strict word. Partial rejection is possible
only at the threshold. Levels zero and one impose no constraint. For
$n=1$ the two chords from the frontier point to the endpoints of the power
curve give the unique rate $\min(b,\max(a,\alpha))$. Indeed both $U(x)/x$
and $(1-U(x))/(1-x)$ strictly decrease on $I$.

For any $n$, if $0<\alpha\le a^n$, rejection must be confined to all-top
words. Every positive-size upper tail uses the all-hit outcome, so only
$x=a$ works in $I$. Symmetrically, only $b$ works when
$0<1-\alpha\le(1-b)^n$.

Take $n\ge2$ at the remaining levels. If a count $j$ is partially used,
every word which can produce it must be tied. For $0<j<n$ these words
include the Cartesian product of $j$ copies of the hit support and $n-j$
copies of the miss support. Varying one letter at a time forces a single
ratio on each support, contrary to the number of ratios. For $j=n$ or
$j=0$ the same argument forces an extreme regime already treated. This
uses the partial-count argument of You~\cite[Sec.~G3]{You}.

A whole tail of at least $k$ hits cannot split an interior class.
The word made entirely of that class would be tied. Replacing one
letter by a higher one requires certain rejection, hence $k=1$.
Replacing one by a lower one requires certain acceptance, hence $k=n$.
Thus only deterministic cuts between classes remain. A cut works
exactly when its tail has size $\alpha$ and the smallest rejected ratio
product is at least the largest accepted one.

Suppose two distinct cuts work, with rates $x_1<x_2$. Strict increase of
each binomial tail in its null rate forces $k_1<k_2$. Call the successive
groups $H,M,L$, so the first cut takes $H$ and the second takes
$H\cup M$. Every disagreement must be tied. All-$M$ words are
disagreements, hence $M$ has one ratio. One $L$ among $n-1$ middle
letters forces $k_2=n$, since otherwise the second test alone rejects
a strictly smaller ratio. One $H$ similarly forces $k_1=1$. For $n\ge3$
the words $HLM^{n-2}$ and $HHLM^{n-3}$ are rejected only by the first
test and have different products. Thus $n=2$. All $HL$ words must tie
with $MM$, forcing one ratio in each outer group and the stated product
identity. The two tail sizes give the size identity. Conversely, under
these identities both cuts make every strict decision correctly and differ
only at ties.

All nontrivial nonempty exact sets are therefore singletons or the same
pair $\{a,b\}$. If they intersect pairwise, any singleton fixes a common
rate. In the absence of a singleton either endpoint works.
\end{proof}

\subsection{Approximate service over unbounded lengths}

The intersection criterion has a quantitative form with a change in
tolerance. The bound below also covers exponentially small levels.

\begin{theorem}[Uniform stability for a fixed pair]\label{reuse:holder}
For each strictly positive finite simple pair $P,Q$ there exist constants
$C<\infty$ and $\zeta>0$ depending only on the pair such that
\[
                       E\le C E_2^\zeta
\]
for every finite menu, independently of its cardinality, lengths and levels.
\end{theorem}

Appendix~\ref{reuse:modulus} gives an explicit sufficient pairwise
tolerance for a prescribed final error. On shorter tasks, the rates
that achieve small loss concentrate near a single point or near the two
endpoints. On longer tasks, the strict gap between raw and binary relative
entropy allows one to select the most informative rate among a set of
candidates that serve the shorter tasks.

\begin{prop}[Two limits of pairwise service]\label{reuse:counter}
For $P=(1,2,2)/5$, $Q=(2,2,1)/5$, take the tasks
$(1,1/3),(1,1/2),(2,9/25)$. Then
\[
 E_2=\frac1{30},\qquad
 E=\frac{1/2-x_*}{5(1-x_*)}=0.0610625386\ldots,\qquad
 x_*=\frac{71-\sqrt{1009}}{140}.
\]
For the fixed pair $P=(1801,198,1)/2000$, $Q=(1,198,1801)/2000$,
there are three-task menus with $E_2\le 2^{-381M}$ and
$E\ge 2^{-342M}$ for every integer $M\ge100000$. In particular this
pair admits no uniform estimate $E=O(E_2^\gamma)$ for $\gamma>114/127$.
\end{prop}

The finite example uses the exceptional two-cut task of
Theorem~\ref{reuse:exact}. The second example varies the levels and lengths
while keeping the two one-letter laws fixed. Appendix~\ref{reuse:limits}
proves both statements. The optimal exponent remains open.

\section{Compression and reuse in two experiments}\label{examples}
We now return to the three benchmarks in \eqref{decomp}, always under the same size constraint for a given task. The first example isolates the role of adaptation. The second shows how the largest compression loss and the largest reuse regret can occur at different lengths.

\subsection{A genuinely adaptive comparison}\label{adaptive}
Here two tasks each admit an exact bit and there is a strict cost to sharing one. The model also permits a direct check of the importance of null histories. In raw order $A,B,C,D$, put $q=.49$, $p=4q/(3+q)=196/349$, $\alpha=q^2$ and
\begin{align*}
 P&=(p,p,1-p,1-p)/2,\\
 Q_t&=\tfrac12\big(q(1+.1t),q(1-.1t),(1-q)(.7+.3t),(1-q)(1.3-.3t)\big),
 \qquad .2\le t\le1 .
\end{align*}
Use the same segment after each raw prefix. At lengths one and two the unique full rejection events are $B$ and $\{A,B\}^2$, with powers $p/2$ and $p^2$. Exact service at both lengths requires three labels. The smallest worst loss using one common bit lies in
\[
 (.0053697945853491,\ .0053697945853494).
\]
The best deterministic bit loses $49/8725$. Appendix~\ref{adproof} gives the optimizing stochastic writer and exact certificates.

If one restricts the null to repeated independent draws from a single $Q_t$, start from the two-trial rule, remove $AA$, and reject on $BC,CB$ with probability $.67q/(1-q)$. Power rises by $p^2/800$. The change in size under the independent law is
\[
 -\frac{2401}{200000000}(251t^2-541t+310)<0.
\]
Yet the worst size of this rule over admissible histories is $.24835944$, exceeding $.2401$. Even the full-data benchmark would change under an independent-null replacement.

\subsection{An aggregate-count comparison}\label{data}
An empirical example illustrates why the distinction in \eqref{decomp} matters. We use the two pooled, held-out rows printed in You~\cite[G6, p.~S14]{You}, from EJ305 detector runs in the data set of Mauritzson et al.~\cite{data}. The counts are ordered by increasing charge band.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrrrr}
\toprule
Run &1&2&3&4&5&6&7&8\\
\midrule
Cesium $Q$&97732&98483&96152&97497&96097&96191&96477&97687\\
Thorium $P$&80186&83940&73660&62230&51967&37935&31643&147511\\
\bottomrule
\end{tabular}
\end{center}
Normalize each row separately and sample independently with replacement at level $.05$. Full data means the eight bands. The fresh bit is optimized for each length. The common bit reports band eight versus the rest at every length. Table~\ref{tabledata} shows the resulting powers.

\begin{table}[ht]
\centering
\caption{Power and losses under the two empirical laws. Differences use unrounded powers.}\label{tabledata}
\small
\setlength{\abovecaptionskip}{3pt}
\vspace{4pt}
\begin{tabular}{rrrrrr}
\toprule
$n$&Full&Fresh bit&Common bit&Compression loss&Reuse regret\\
\midrule
1&.10299804&.10299804&.10299804&.00000000&.00000000\\
2&.14882418&.13905185&.12683317&.00977233&.01221868\\
3&.19169699&.17966302&.17633000&.01203396&.00333302\\
4&.22918318&.18649433&.18649433&.04268885&.00000000\\
5&.26340538&.20931656&.20035815&.05408882&.00895841\\
6&.29601329&.23918077&.22877713&.05683253&.01040363\\
7&.32746171&.27019523&.26829657&.05726648&.00189866\\
8&.35791863&.27396568&.27396568&.08395294&.00000000\\
\bottomrule
\end{tabular}
\end{table}

The largest full-to-common loss is $.08395294486193\ldots$ at length eight. All of it is compression loss. The largest reuse regret is $.01221868403449\ldots$ at length two. The same common bit minimizes both worst losses, by the certificates in Appendix~\ref{reproduce}. In particular a large disadvantage relative to full data can coexist with zero cost of reuse at that length.

These are fitted-law powers conditional on the printed aggregates. The calculations involve no new test run or held-out evaluation of the selected common bit. They do not estimate detector drift or separate source effects from background and operating conditions.

\section{A fixed read interface}\label{storage}
The recorder alphabet bounds how many names a reading can leave. A later computation may also limit how the stored name is used. The distinction is operational in the retained-record criterion of Maley~\cite[Proposition~3.1]{Records}, where a common coloring and a constrained lookup are separate requirements. The timing of the query also matters in transmission and retention problems~\cite{Deadline}. We impose the following one-packet interface and derive its testing costs directly.

Use a simple pair on $L,M,H$,
\[
 P=(1/8,1/4,5/8),\qquad Q=(1/2,1/4,1/4),\qquad
 \alpha=1/4,\qquad n\in\{1,2\}.
\]
The unique full tests reject on $H$ and on $\{M,H\}^2$, respectively, by strict likelihood separation. They have powers $5/8$ and $49/64$. Each requires two labels in isolation. Together they require three because $H$ must be distinguished from both other letters and $M$ from $L$ even with the same second symbol $H$. Thus two tasks on three raw letters suffice, the smallest numbers of tasks and letters permitting such a strict separation.

A single independently applied writer leaves at most $k$ names per observation. The first name $y$ supplies one fixed vector $a(y)\in\mathbb R^d$ chosen without the task or second name. The receiver knows the task and, at length two, the second stored name $y'$. Rejection probabilities must be
\[
 c^\top a(y)\qquad\text{and}\qquad c(y')^\top a(y)
\]
with distinct coefficient choices permitted for the two tasks. They must already belong to $[0,1]$ on every reachable input. There is no free offset, clipping, nonlinear decoding or feedback. A final Bernoulli draw is permitted. Delivery of the second name is the same throughout and lies outside the counted first packet. Width counts real scalars under this linear rule.

\begin{prop}\label{width}
The least possible worst full-power loss at this interface is
\[
\begin{array}{ccc}
\toprule
\text{storage } k& d=1& d\ge2\\
\midrule
1&33/64&33/64\\
2&(8-\sqrt{37})/16&(8-\sqrt{37})/16\\
\ge3&(13-\sqrt{97})/32&0\\
\bottomrule
\end{array}
\]
\end{prop}
\begin{proof}
One name allows only constant decisions. With three names and two slots send $\one_H$ and $\one_{\{M,H\}}$. Selecting the first coordinate or multiplying the second by the corresponding indicator of the side name gives exact service.

For two names first grant an unrestricted reader. The raw one-step frontier $U$ has slopes $5/2,1,1/4$ with internal knots $1/4,1/2$. Outside the middle segment the endpoint bit at the nearer knot simulates the frontier bit by thinning hits or misses. In the middle let $x$ denote the null hit rate and $s=U(x)=x+3/8$. The two unrestricted powers are
\[
 B_1=\frac{s}{4x},\qquad
 B_2=s^2+\frac{(1/4-x^2)s(1-s)}{x(1-x)}
     =-\frac18+\frac{99}{256(1-x)}+\frac{15}{256x}.
\]
The first decreases and the second is convex. Equal deficits require $44x^2-8x-3=0$, with root $x_\ast=(2+\sqrt{37})/22$. Left of the root, $B_2$ cannot exceed its value there by convexity and the larger second loss $9/64$ at $1/4$. To the right $B_1$ cannot increase. Substitution gives the claimed value. Use $w=(0,4x_\ast-1,1)$ and send the first bit itself. At length one the coefficient is $1/(4x_\ast)$. At length two reject on $11$ and on $10$ with probability $(1/4-x_\ast^2)/(x_\ast(1-x_\ast))$, which is at most one. This implements both powers with a single scalar.

Finally allow any number of names and just one scalar. Unless all decisions vanish, some coefficient is nonzero. Positivity and independent writing make every pair of reachable names possible. All packets therefore have the same weak sign. Reverse the sign if needed and normalize their maximum to one, adjusting coefficients inversely. Every used coefficient belongs to $[0,1]$. Averaging over the writer gives raw tests $cf(x_1)$ and $f(x_1)h(x_2)$ with $c,f,h$ in $[0,1]$. The average profile $f$ need not attain one.

Write $x=Qf$. The case $x=0$ gives zero power. Otherwise put $t=\min(1,1/(4x))$. The two power bounds are $U(x)t$ and $U(x)U(t)$ since $c,Qh\le t$. For $x\le1/4$ the second is at most $5/8$, and for $x\ge1/2$ the first is at most $7/16$. In the middle both are attained with three names by
\[
 f=(0,4x-1,1),\qquad c=t,\qquad h=(1/(2x)-1,1,1).
\]
The first power decreases while the second, $(x+3/8)(3/4+1/(16x))$, increases. The crossing solves $32x^2-2x-3=0$, giving $x=(1+\sqrt{97})/32$ and the advertised loss. This proves the converse under the stated interface.
\end{proof}

\section{What finite checks can establish}\label{scope}
For an interior bit, the two orders of the mixed count turn the failure of a reconstruction into a measurable power loss at one prescribed size. With three reports the two cumulative probabilities can favor different null choices. As the continuation test changes, this conflict can make a previously immaterial distinction necessary. The same issue arises in a different form for archives. A writer must be chosen once, before the task is known.

The outstanding questions have distinct scales. For the three-report family the bounds on first failure leave a gap between powers $2/3$ and $1$ of the inverse shortfall. For a common bit the obstruction involves only two tasks at zero error, yet the optimal exponent for converting small pairwise loss to simultaneous loss remains undetermined. Both questions require keeping the performance benchmark fixed. In particular, \eqref{decomp} shows why a comparison with full data alone cannot measure the cost of reuse.

\appendix
\clearpage

\section{How long the three reports remain exact}\label{app:onset}

We prove the lower bounds in Theorem~\ref{timing}. The first estimate counts words whose likelihood ratios fall in two adjacent intervals. It gives an explicit period of equality. A closer examination of words with few occurrences of $B$ gives the larger asymptotic order.

\subsection{The slope comparison}

Put $R=1.6$ and $G_j(w)=L_j(w)-1+w$. Write $\pi=PW$ and $q_s=Q_sW$, so $q_0=(.15,.45,.4)$. By subtracting the total signed mass in the support formula we obtain
\[
 G_j(w)=\min_D\sum_{y^j}\bigl[wD(y^j)-\pi^{\otimes j}(y^j)\bigr]_+ ,
\]
where $D$ ranges over the report laws of all admissible policies. The recursion for $L_j$ also holds for $G_j$, since the affine terms cancel. In particular $G_j$ is convex with slopes in $[0,1]$.

Suppose $F_j=L_j$ and fix $z>0$. Write $D_\pm=G'_{j,\pm}$ for the one-sided derivatives, and put
\[
 \mathcal A=D_+(z)-D_-(.5z),\qquad
 \mathcal B=D_-(Rz)-D_+(z).
\]
The right derivative at $s=0$ of the objective in the report recursion, divided by $z$, is
\begin{equation}\label{onset:criterion}
 .003\mathcal A-(\dd/4)\mathcal B .
\end{equation}
If this is nonnegative, convexity makes $s=0$ a minimizer. The two raw ratios in $A$ then coincide. Equality at length $j+1$ also follows if $G_j$ is affine across the split at some minimizer.

For $zR^j\le2$ the split lies where $G_j=0$, by the constant reference law. For $z\ge2^j$ the same law gives $L_j(z)=0$ and $\mathcal B=0$. These cases cover $j=0$. On $2^{j-1}\le z<2^j$ rejection on $A^j$ attains the reference optimum $.30^j-z(.15)^j$, since all conditional probabilities of $A$ are at most $.15$. At the left endpoint one may also reject with probability $1/2$ on $A^{j-1}B$. This word has zero reference residual and the terminal null expectation
\[
 q_s(A)+q_s(B)/2=.375+(-.0015+\dd/8)s
\]
is maximized at zero. The two supporting lines give a slope jump of $G_j$ there of at least $.225(.15)^{j-1}$. Thus $\mathcal A\ge .225(.15)^{j-1}$ and $\mathcal B\le .15^j$, enough for \eqref{onset:criterion}.

It remains to treat $zR^j>2$ and $z<2^{j-1}$. For a word $Y^l$ sampled from $q_0^{\otimes l}$ write $y_l=z\prod_{i=1}^l q_0(Y_i)/\pi(Y_i)$ and use $\Pr_0$ for this probability. Define
\[
 \mu=\Pr_0\{1/.96\le y_j<1/.53\},\qquad
 \nu=\Pr_0\{1/1.65\le y_j<1/.96\},\qquad
 \rho=\tfrac14 j\dd e^{j\dd/1.8}.
\]
We claim that
\begin{equation}\label{onset:secants}
 \mathcal A\ge(1-100\rho)\mu,\qquad
 \mathcal B\le(1+80\rho)\nu+62.5\rho\mu .
\end{equation}
For $t>0$ let $E_t=\{y_j\ge1/t\}$ and $m_t=\Pr_0(E_t)$. Every admissible policy assigns $E_t$ probability at least $m_t-\epsilon_t$, where
\[
 \epsilon_t=\rho\Pr_0\{1/(Rt)\le y_{j-1}<1/t\}.
\]
Indeed, in the order $A<B<C$, each conditional law stochastically dominates
$q'=(.15,.45+\dd/4,.4-\dd/4)$. Backward conditioning bounds the probability of the increasing event $E_t$ below by its probability under the product of $q'$. Replace $q_0$ by $q'$ one coordinate at a time. The move of mass $\dd/4$ from $C$ to $B$ changes membership only on the displayed interval for the other coordinates. The density ratio from the coordinates already changed is at most $(1+\dd/1.8)^j$.

The same event gives, for $u\ge0$,
\[
 G_j(uz)\ge uz(m_t-\epsilon_t)-\pi^{\otimes j}(E_t),\qquad
 G_j(tz)\le tz m_t-\pi^{\otimes j}(E_t).
\]
For the second inequality take the reference law. Using the resulting secants with $(u,t)=(1,.96),(.5,.53),(R,1.65)$ gives
\begin{align*}
 D_+(z)&\ge m_{.96}-25\epsilon_{.96},\\
 D_-(.5z)&\le m_{.53}+(.5/.03)\epsilon_{.53},\\
 D_-(Rz)&\le m_{1.65}+32\epsilon_{1.65}.
\end{align*}
Appending $C,B,C$, respectively, puts the three exceptional events inside the intervals for $\mu,\mu,\nu$. The errors are therefore bounded by $\rho\mu/.4,\rho\mu/.45,\rho\nu/.4$, proving \eqref{onset:secants}.

\subsection{An explicit initial interval}

Each word in the interval for $\nu$ can be moved into the interval for $\mu$ by the following replacements. Choose any eligible positions.
\begin{itemize}
\item If $A$ occurs and $y_j\le .9$, change $A$ to $B$. If $A$ occurs and $y_j>.9$, change $B$ to $C$ when possible, otherwise change one $A$ and one $C$ to two $B$'s. The all-$A$ word is excluded by $z<2^{j-1}$.
\item If $A$ is absent and $y_j\ge .66$, change $B$ to $C$. Otherwise change two $B$'s to two $C$'s. In this last case the number $k$ of $B$'s is at least three, since $y_j=zR^j/R^k$ and $zR^j>2$.
\end{itemize}
The four possible multipliers of $y_j$ are $2,R,1.25,R^2$. Counting inverse choices and weighting by the original-to-image probability ratio gives
\[
 \nu\le
 \left[
 j\left(\frac{.15}{.45}+\frac{.45}{.4}\right)
 +j(j-1)\frac{.15\cdot .4}{.45^2}
 +\binom j2\left(\frac{.45}{.4}\right)^2
 \right]\mu
 \le(1.46j+.94j^2)\mu .
\]
For $0<\dd\le .000075$ and $j\le .09/\sqrt{\dd}$ we have $j\dd\le .00078$, $j^2\dd\le .0081$ and $\rho<.0002$. Thus \eqref{onset:secants} gives
$\dd\mathcal B\le .009\mu$ and $.012\mathcal A\ge .01176\mu$.
Induction proves equality at every level through $1+\lfloor .09/\sqrt{\dd}\rfloor$ trials. This includes the initial range in Theorem~\ref{delay}, since its choice of $\dd$ gives
$K^2\dd\le K(.15)^K/1000\le .00015$.

\subsection{Refining the count for words with few middle reports}

We now prove, for $j\dd$ sufficiently small, that in the intermediate range
\begin{equation}\label{onset:goal}
 \mathcal B\le C_1(j+j^3\dd)\mathcal A
\end{equation}
with an absolute constant $C_1$. This suffices because $j\dd+j^3\dd^2$ is small for $j\le c\dd^{-2/3}$ with sufficiently small $c>0$.

The replacement of $A,C$ by $B,B$ leaves exactly two $B$'s in the image, so only two inverse choices are possible. For the replacement of two $B$'s by two $C$'s, count every possible pair in the original word. At fixed $k$ the resulting factor is at most
\[
 \left(\frac{.45}{.4}\right)^2
 \frac{\binom{j-k+2}{2}}{\binom{k}{2}} .
\]
There is at most one $k$ with $1/1.65\le zR^{j-k}<.66$, since adjacent values differ by a factor $R$. If there is no such $k$, or if $k\ge c_0\sqrt j$ for a fixed small $c_0>0$, the improved count gives $\nu=O(j)\mu$. This proves \eqref{onset:goal} by \eqref{onset:secants}. In the remaining case set
\[
 3\le k<c_0\sqrt j,\qquad x=R^{j+1}z=R^k e^h,\qquad -.04\le h\le .06 .
\]
The bounds on $h$ follow by multiplying the interval for $y_j$ by $R$. We estimate the slopes directly in this case.

\paragraph{A recursion for slopes.}
Let $\mathcal S_l(u)=(.4)^{-l}\partial G_l(u/R^l)$, with the subdifferential taken in the original price, and let $S_{l,+}(u)$ denote its largest element. Put
\[
 q=.45/.4,\qquad U_{l,p}=q^p\binom lp,\qquad
 \lambda=-\log(1-\dd/R),
\]
using $U_{l,p}=0$ for $p<0$ or $p>l$. For any $S\in\mathcal S_l(u)$ and minimizing $s$ at $w=u/R^l>0$, there exist
$T_i\in\mathcal S_{l-1}(u\theta_i/R)$, $(\theta_A,\theta_B,\theta_C)=(a_s,b_s,c_s)$, satisfying
\begin{align}
 S&=\sum_{i=A,B,C} q_s(i)T_i/.4,\label{onset:compatible}\\
 -.003T_A+(.003+\dd/4)T_B-(\dd/4)T_C&\le0\qquad(s>0).\label{onset:sign}
\end{align}
To see this, use the joint variables $w,r=ws$ with $0\le r\le w$. The child arguments are linear in these variables. The vector $((.4)^l S,0)$ supports the joint constrained objective at the minimizing pair, by the supporting inequality for its minimum over $r$. The convex subgradient sum rule gives child subgradients and a normal to the constraint cone. This normal is orthogonal to $(1,s)$ and has nonnegative second coordinate if $s>0$. Taking the two corresponding components gives \eqref{onset:compatible} and \eqref{onset:sign} with the same child subgradients.

By \eqref{onset:sign}, replacing the weights in \eqref{onset:compatible} by $q_0(i)/.4$ can only increase the sum. For $s>0$ we also have $T_B\le T_A+(\dd/.012)T_C$. For $s=0$ the middle argument is $u/R$. Combining the two cases by monotonicity gives
\begin{equation}\label{onset:major}
 S\le 1.5S_{l-1,+}(u/3.2)+qS_{l-1,+}(u/R)+(1+94\dd)S_{l-1,+}(u).
\end{equation}

\paragraph{Upper estimates.}
For $1\le p\le\sqrt l/4$, $l\dd\le1$ and $g\le .06$, expansion of \eqref{onset:major} yields
\begin{align}
 S_{l,+}(R^p e^g)&\le C_2 U_{l,p-1}\bigl(1+\min\{l/p,g_+/\lambda\}\bigr),\label{onset:upper}\\
 S_{l,+}(R^p e^g/3.2)&\le C_2 U_{l,p-3}.\label{onset:shift}
\end{align}
Indeed $S_{0,+}(u)=\mathbf 1_{\{u\ge1\}}$. A contributing term with $a$ first and $b$ middle branches needs $2.47a+b\le p+.13$, since $\log_R(3.2)>2.47$ and $.06/\log R<.13$. Except for $a=0,b=p$ we have $a+b\le p-1-a$. With an initial divisor $3.2$ we have $a+b\le p-3-a$ in every case.

For $t=p-1$ or $p-3$, the terms with $a+b\le t-a$ are absent if $t<0$. Otherwise their multinomial weight at fixed $a,b$, divided by $U_{l,t}$, is at most
\[
 e^{94l\dd}\frac{(4p/3)^a}{a!}
 \left(\frac{2p}{l}\right)^{t-a-b}.
\]
This follows by choosing first the $a+b$ positions, then the $a$ first branches. Summing in $b$ gives a geometric series starting at exponent $a$. The remaining sum is bounded by a constant times $\exp(8p^2/(3l))$.

For the exceptional term stop the expansion at the $p$th middle branch. With $r$ positions left the remaining slope is exactly
\[
 S_{r,+}(e^g)=e^{-r\lambda}\mathbf 1_{\{g\ge r\lambda\}} .
\]
The all-$C$ word gives the lower bound for the residual and the constant choice $s=1$ attains it on a neighborhood of this argument, since $e^{.06}b_1/R<1$. The number of possible choices of the middle positions is at most
$\min\{\binom lp,(1+g_+/\lambda)\binom l{p-1}\}$. Their weights are bounded by $q^p e^{94l\dd}$. This proves \eqref{onset:upper} and \eqref{onset:shift}.

At $l=j$, $p=k$, these estimates bound $\mathcal B$ above by $(.4)^j S_{j,+}(x)$ and control the term $D_-(.5z)$ by $(.4)^j S_{j,+}(x/3.2)$. Independently, words with $k-2$ middle reports and otherwise $C$ have $y_j=R e^h$ in the interval for $\mu$. Thus for small $j\dd$,
\begin{equation}\label{onset:base}
 \mathcal A\ge\tfrac12(.4)^j U_{j,k-2}.
\end{equation}

\paragraph{A lower estimate from selected paths.}
For $h\ge0$ we need more information about $D_+(z)=(.4)^j S_{j,+}(x/R)$. Expand \eqref{onset:compatible} from $x/R$, retaining paths with $m=k-1$ middle reports and otherwise $C$. The other terms are nonnegative. At a prefix with $l$ positions and $p\ge1$ middle reports still required, write the normalized argument as $R^p e^g$. After every step cap the new exponent at $h$. If this strictly reduces the argument, any subgradient at the reduced argument is at most the original chosen one. If unchanged, retain the chosen subgradient. This procedure gives a lower bound for the sum.

Require along the path that
\begin{equation}\label{onset:prefix}
 p=1\quad\text{or}\quad l\ge C_0p^2
\end{equation}
whenever $p\ge1$, for a sufficiently large absolute integer $C_0$. We claim that if $g\ge-j\lambda$ then every minimizing choice satisfies $\log b_s\le 2j\lambda$. Otherwise the middle child has argument $R^{p-1}e^{g+\log b_s}$. On every word with $p-1$ middle reports and otherwise $C$, its price times the null-to-signal ratio is at least
$e^{g+\log b_s-(l-p)\lambda}>1$
under every continuation law. The strict bound persists on a left neighborhood of this price. Each law's sum of positive parts therefore has a common lower bound on its increment, obtained by summing the minimum null masses of those words. Taking the minimum over laws preserves that bound, yielding
\[
 T_B\ge e^{-j\lambda}U_{l-1,p-1}.
\]
On the other hand \eqref{onset:upper}--\eqref{onset:shift} give, for $p\ge2$,
\[
 T_A\le C_3(p/l)U_{l-1,p-1},\qquad
 T_C\le C_3(l/p)U_{l-1,p-1}.
\]
Here $C_0\ge32$ ensures $p\le\sqrt{l-1}/4$. For $p=1$ the first term vanishes and $T_C=O(l)$ by the same expansion, using the trivial bound for bounded $l$. Since $s>0$ in the proposed violation, \eqref{onset:sign} contradicts the lower estimate for $T_B$ once $C_0$ is large and $j\dd$ is small. This proves the claim.

Now $\log b_s\ge s/151$ and $\lambda\le\dd$, so $s\le400j\dd$. On a $C$ branch the exponent decreases by $-\log(1-s\dd/R)\le s\lambda$. A middle branch cannot lower the capped exponent. Inductively, until the last middle report,
\[
 g\ge h-400j^2\dd\lambda\ge-j\lambda .
\]
Put $D_*=h/\lambda-400j^2\dd$. If the last middle report is followed by fewer than $D_*$ occurrences of $C$, the terminal residual is strictly positive along this path. Its contribution to the slope is at least $q^m e^{-j\lambda}$ by \eqref{onset:compatible}.

To count such paths, assume $D_*>0$ and choose the $m$ middle positions uniformly. Given a last position $t\ge j/2$, the preceding $m-1$ are uniform among the first $t-1$ slots. A violation of \eqref{onset:prefix} requires at least $p-1$ earlier middle positions in the final $C_0p^2$ slots for some $p\ge2$. The union bound gives probability at most
\[
 \sum_{p=2}^m\left(\frac{3e m C_0 p^2}{j(p-1)}\right)^{p-1}
 \le\sum_{p=2}^m (6e C_0 c_0^2)^{p-1}\le\tfrac12
\]
upon choosing $c_0\le1/4$ with $c_0^2\le1/(18e C_0)$. Take $r=\min\{\lfloor j/2\rfloor,\lceil D_*\rceil\}$. The unconditional probability of at least one middle report in these last $r$ positions is at least $1-e^{-mr/j}$. Thus at least a constant times $\min\{1,mD_*/j\}$ of the paths qualify, also when $0<D_*<1$. Multiplying by their weights and using $U_{j,m}/U_{j,m-1}=q(j-m+1)/m$ gives
\[
 S_{j,+}(x/R)\ge c' U_{j,k-2}\min\{j/k,(D_*)_+\}
\]
for an absolute $c'>0$. The bound is trivial if $D_*\le0$, including the case $h<0$.

\paragraph{Conclusion.}
Subtract the upper bound at $x/3.2$ and use \eqref{onset:base} to absorb the subtracted term, since $U_{j,k-3}=O(U_{j,k-2})$. We obtain
\[
 \mathcal A\ge c''(.4)^j U_{j,k-2}
 \bigl(1+\min\{j/k,(h/\lambda-400j^2\dd)_+\}\bigr).
\]
The corresponding factor in \eqref{onset:upper} for $\mathcal B$ is at most $1+400j^2\dd$ times as large, and $U_{j,k-1}/U_{j,k-2}=O(j/k)$. This proves \eqref{onset:goal}. By \eqref{onset:criterion} the induction now gives equality at every level for an initial interval of length $\Omega(\dd^{-2/3})$. The argument specifies no numerical constant for this last order. Both initial intervals also hold when the writer can be redesigned, since the prescribed writer already attains raw power.
\section{A finite certificate for a band of prices}\label{app:band}

We prove Lemma~\ref{band}. The proof first detects a strict gap near the
kink at normalized price one. Convexity then carries the gap to a closed
interval large enough for the path argument. All logarithms in this
appendix are natural.

\subsection{Path estimates between successive powers}

Let \(j\ge\lceil 10/\dd\rceil\), \(t=v/b\), and
\(A_k=\binom jk 1.8^k\). For \(0\le k\le31\) and \(1\le u\le t\) we claim
\begin{equation}\label{band:path}
 A_k(u-1-.008u)\ \le\ H_j(t^ku)\ \le\ A_k(u-1+.005u).
\end{equation}
Indeed, writing \(p=(.30,.45,.25)\), the residual is
\[
 H_j(x)=\min_\pi \sum_{w\in\{A,B,C\}^j}
 \frac{p^{\otimes j}(w)}{.25^j}
 \left[x\frac{Q_\pi(w)}{v^j p^{\otimes j}(w)}-1\right]_+ ,
\]
where \(Q_\pi\) denotes a projected null path law. Under constant \(s=1\)
each \(B\) multiplies the normalized ratio by \(1/t\) and each \(A\)
by \(.49/v<1/t^2\). Thus only words with at most \(k\) letters other
than \(C\) can contribute. Those with exactly \(k\) contribute
\(A_k(u-1)\). With \(k-i\) such letters, \(i\ge1\), at most \(i\)
can be \(A\). Dividing this contribution by \(A_k u\) bounds it by
\[
 \frac{\binom j{k-i}}{\binom jk}
 \left(\frac{t}{1.8}\right)^i
 \sum_{a=0}^{\min(i,k-i)}\binom{k-i}{a}(2/3)^a
 \ \le\
 \left[\frac{31}{133333-31}\,\frac89
       \left(1+\frac{2\cdot31}{3}\right)\right]^i .
\]
Here \(j\ge133333\) since \(\dd\le.000075\), and the finite sum is at
most \((1+2k/3)^i\). Summing the geometric bound gives less than \(.005\).

For the lower bound, keep only words with \(k\) letters \(B\) and the
rest \(C\). Average uniformly over their positions. For any policy,
let \(Z\) denote the log of the constant-\(1\) path probability divided
by that policy's path probability. With \(r\) letters \(B\) left in
\(l\) positions, the conditional expected contribution to \(Z\) is
\[
 \frac rl\log\frac{b}{b_s}+
 \left(1-\frac rl\right)\log\frac{v}{c_s}
 \ \le\ (1-s)\left[\beta\frac rl-
              \frac{\dd}{1.6}\left(1-\frac rl\right)\right].
\]
This holds for the policy's choice at each prefix. The bound is
nonpositive unless \(l<k(1+1.6\beta/\dd)\), and in all cases is at
most \(\beta r/l\). The unconditional mean of \(r/l\) is \(k/j\).
Consequently
\[
 \mathbb E Z\le\frac{.007 k^2}{j}
               \left(1+\frac{1.6\cdot.007}{\dd}\right)<.008 .
\]
The retained sum is \(A_k\mathbb E[(u e^{-Z}-1)_+]\), so
\(e^{-Z}\ge1-Z\) proves the other half of \eqref{band:path}.

\subsection{A penalty for first choices away from the endpoint}

Suppose \(x=t^k u\), \(2\le k\le30\), and
\[
 k\log t+.03\le\log x\le(k+1)\log t-.03 .
\]
Then \(u\ge1.03\) and \(u\le t/1.03\). By convexity and \eqref{band:path},
the secant from \(t^k\) to \(x\) and that from \(x/t\) to \(t^k\)
respectively give
\begin{align*}
 x H'_{j,+}(x)&\ge
 u A_k\left(1-\frac{.008u+.005}{u-1}\right)\ge .5uA_k,\\
 (x/t) H'_{j,-}(x/t)&\le
 u A_{k-1}\left(1+\frac{.005t+.008u}{t-u}\right)\le1.5uA_{k-1}.
\end{align*}
The second bound uses the upper estimate at \(t^k\) with index \(k-1\).
Let \(\Phi(s)=1.2H_j(xa_s/v)+1.8H_j(xb_s/v)+H_j(xc_s/v)\).
Its first term is nonincreasing, so
\[
 \Phi'_-(1)\le uA_k\left[
 \frac{1.8\beta}{b}\frac{1.5k}{1.8(j-k+1)}
       -\frac{.5\dd}{v}\right]\le-.25\dd\,uA_k .
\]
The last inequality uses \(j\dd\ge10\), \(\beta<.007\) and \(v\le1.6\).
For \(s<.99\), convexity and \(A_k\ge1.8j\) imply that
\(\Phi(s)-\min\Phi\ge.0025\dd\,uA_k>10^{-5}\).
The corresponding raw objective dominates \(\Phi(s)\), so these choices
already give the required gap.

\subsection{Carrying a gap to the parent price}

Write \(D_j=\widehat H_j-H_j\). For fixed \(s\) the raw split has
arguments
\[
 l=x(.5-.015s)/v,\qquad r=x(.5-.005s)/v,\qquad m=(l+r)/2.
\]
Its excess over the first term of \(\Phi(s)\) is
\(.6[\widehat H_j(l)+\widehat H_j(r)-2H_j(m)]\).
This is at least \(1.2D_j(m)\), and also at least \(.6D_j(w)\) for
every \(w\in[l,r]\). Indeed, the sum at the endpoints dominates the
sum at \(w,l+r-w\) by convexity of \(\widehat H_j\). Subtracting the
two corresponding values of \(H_j\) gives the latter bound by convexity
of \(H_j\) and nonnegativity of \(D_j\). The middle term transfers a gap
at \(xb_s/v\) with factor \(1.8\).

For any \(s\), the decrement \(\log(x/m)\) is in \([1.1630,1.1840]\).
For \(s\ge.99\) the middle decrement \(\log(v/b_s)\) belongs to
\([.4632,.4635]\), and
\[
 \log(x/r)<1.1733,\qquad \log(x/l)>1.1932 .
\]
In particular \([\log x-1.1930,\log x-1.1735]\) lies in the log of the
split interval. If it contains zero, \(l<e^{-.0002}\) and
\(r>e^{.0002}\). Since \(H_j\) vanishes through one and dominates
\((x-1)_+\), its slope jumps there by at least one. Subtracting that
hinge leaves a convex function. The split excess is therefore at least
\(.6\min(1-l,r-1)>10^{-5}\).

\subsection{Integer interval verification}

Here are full instructions to reproduce the finite coverage check.
Use closed cells \(I_i=[i,i+1]/10000\) in the coordinate \(\log x\).
Let \(B_i\) count unmarked cells of indices strictly below \(i\), with
\(B_0=0\). At each index \(i=0,\ldots,139999\), interpret
\(C(p,q)\) as \(0\le p<q\le i\) and \(B_p=B_q\), testing the index
bounds first. Put
\[
 k=\lfloor i/4634\rfloor,\quad p=i+1-11930,\quad q=i-11735 .
\]
Mark \(I_i\) if \(C(i-11840,i+1-11630)\) holds. This covers every
possible center \(m\). In addition, if
\[
 2\le k\le30,\qquad 4634k+300\le i,\qquad i+1\le4632(k+1)-300,
\]
mark \(I_i\) whenever at least one of the following holds.
\begin{enumerate}
 \item \(p\le0\le q\). Every split for \(s\ge.99\) crosses the kink
 with the margins above.
 \item \(C(i-4635,i+1-4632)\). All middle arguments for \(s\ge.99\)
 lie in marked cells.
 \item \(0\le p<q\) and \(B_q-B_p<q-p\). A whole marked cell lies
 in the common part of the split intervals for \(s\ge.99\).
\end{enumerate}
Set \(B_{i+1}=B_i\) for a marked cell and \(B_{i+1}=B_i+1\) otherwise.
The result is \(B_{126000}=B_{138000}=62538\), covering the closed band.
The lattice test is conservative since \(.4632\le\log t\le.4634\).
The logarithmic enclosures here follow, for each positive rational
endpoint \(z\), by using \(h=(z-1)/(z+1)\) and
\[
 \left|\log z-2\sum_{i=0}^{39}\frac{h^{2i+1}}{2i+1}\right|
 \le \frac{2|h|^{81}}{81(1-h^2)} .
\]

Each transfer decreases the log argument by at least \(.4632\).
Starting at or below \(13.8\), fewer than 32 successive applications
are needed, including the terminal split. Thus
\(J\ge\lceil10/\dd\rceil+32\) keeps the continuation length in the
range of \eqref{band:path} throughout. At every step the bounds hold
for each first choice, so minimization preserves them. The normalized
gap on the entire band is at least
\(10^{-5}(.6)^{32}>10^{-13}\), proving Lemma~\ref{band}.
\section{A uniform modulus for common-bit loss}\label{reuse:modulus}

We prove Theorem~\ref{reuse:holder}. The simple pair and the canonical
rates $x\in I=[a,b]$ are as in Section~\ref{reuse:section}. Assume at
least three distinct likelihood ratios. The proof gives a number
$\epsilon_0(\tau)>0$ such that $E_2\le\epsilon_0(\tau)$ implies
$E\le\tau$ for every $0<\tau<1/4$. The length cutoff used in the proof
will grow only logarithmically in $1/\tau$.

\subsection{The likelihood scales}

List \emph{all} distinct one-letter ratios in decreasing order
$\lambda_1>\cdots>\lambda_m$. Set
\begin{align*}
 H&=\lambda_1,\quad H_2=\lambda_2,\quad
 L=\lambda_m,\quad L_2=\lambda_{m-1},\quad R_0=\log(H/L),\\
 g&=\min_{1\le i<m}\log(\lambda_i/\lambda_{i+1}),\qquad
 s=\lfloor R_0/g\rfloor+1,\qquad n_0=2s.
\end{align*}
A replacement by any higher class gains at least $g$ in log likelihood,
even when the two classes are both interior. This is why $g$ uses all
adjacent gaps.

For $p=U(x)$ let $\mathbb P_x$ and $\mathbb Q_x$ denote the product
laws of the reported bits at the current length $n$. Their one-step
parameters are respectively $p$ under the signal and $x$ under the null.
Use natural logarithms and put
\[
 D_*=D(P\Vert Q),\quad
 C(x)=D\bigl(\operatorname{Ber}(p)\Vert\operatorname{Ber}(x)\bigr),
 \qquad \Delta=D_*-\max_{x\in I} C(x).
\]
Here $D$ is relative entropy. We have $\Delta>0$. Equality in relative
entropy data processing would require the raw ratio to be constant
among all letters that can give the same report, by strict convexity
of $u\log u$. Two reports cannot do this. Continuity on $I$ then gives
strict separation. The maximum of $C$ can be found among the frontier
knots by joint convexity on each affine piece.

Write $p_-=U(a)$, $p_+=U(b)$ and let
\[
 m_0=\min\{p_-(1-p_-),p_+(1-p_+)\},\qquad
 \ell=4\min\{p_--a,p_+-b\}.
\]
Both are positive. On $I$ we have $p(1-p)\ge m_0$ and
$\log(p/(1-p))-\log(x/(1-x))\ge\ell$ by concavity of $U(x)-x$
and the derivative bound $1/[x(1-x)]\ge4$.

For the target $\tau$, define
\[
 c=R_0\sqrt{\tfrac12\log(1/\tau)},\qquad u=1+2c/\ell,\qquad
 \rho=\exp\!\left[-\tfrac43(u^2/m_0+\log 2)\right].
\]
Choose the least integer $N\ge\max\{n_0,(2u/p_-)^2\}$ satisfying
\begin{equation}\label{reuse:cutoff}
 e^{-N\Delta^2/(8R_0^2)}+e^{-N\Delta/4}\le\min\{\tau/2,\rho/8\},
 \qquad e^{-c\sqrt N}\le\rho/8 .
\end{equation}

\subsection{A single ordering suffices for the longer tasks}

Suppose $E_2\le\epsilon\le\min\{\tau/2,\rho/8\}$. Call a canonical
rate feasible for task $h$ if $R_h(x)\le\epsilon$. Ignore the trivial
levels zero and one. Consider $n>N$ and write $q=n^{-1}\log(1/\alpha)$.
The log likelihood $S=\log(d\mathbb P_x/d\mathbb Q_x)$ has mean $nC(x)$
under the signal. Each of its summands lies in $[\log L,\log H]$.

If $q\ge D_*-\Delta/2$, split the power of any size-$\alpha$ reader at
$S=n(D_*-3\Delta/4)$. Above this point Hoeffding's inequality bounds the
signal probability by $e^{-n\Delta^2/(8R_0^2)}$. Below it the rejection
probability under the signal is at most $\alpha e^{n(D_*-3\Delta/4)}
\le e^{-n\Delta/4}$. By \eqref{reuse:cutoff} and singleton feasibility
even the raw power is at most $\tau$. Every rate suffices.

If $q<D_*-\Delta/2$, the raw test rejecting at log likelihood at least
$nq$ is valid by change of measure. Its miss probability is at most
$e^{-n\Delta^2/(2R_0^2)}$ by Hoeffding's inequality. Thus every feasible
rate has optimal miss at most $\rho/4$. We claim that such a rate satisfies
\begin{equation}\label{reuse:info}
                     C(x)>q+c/\sqrt n.
\end{equation}
Otherwise put $p'=p-u/\sqrt n$, which lies in $(0,1)$ by the choice of
$N$. Under the product law $\mathbb P'$ of bits with parameter $p'$,
the event $F=\{|K-np'|\le\sqrt n\}$ for the hit count $K$ has probability
at least $3/4$ by Chebyshev's inequality. On $F$ we have
\[
 S-nC(x)=(K-np)\log\frac{p(1-x)}{x(1-p)}
       \le-\ell(u-1)\sqrt n=-2c\sqrt n .
\]
Consequently $S\le nq-c\sqrt n$ there. Also
\[
 D(\mathbb P'\Vert\mathbb P_x)\le
 \frac{n(p'-p)^2}{p(1-p)}\le u^2/m_0,
\]
using $\log t\le t-1$. Applying data processing to the indicator of $F$
bounds this divergence below by
$\mathbb P'(F)\log(1/\mathbb P_x(F))-\log2$. Hence
$\mathbb P_x(F)\ge\rho$. A size-$\alpha$ test can reject on $F$ with
signal probability at most $e^{-c\sqrt n}\le\rho/8$, contradicting the
miss bound. This proves \eqref{reuse:info}.

Every $y$ with $C(y)\ge C(x)$ now meets the target $\tau$ for this
task. Indeed the reported test at log likelihood $nq$ is valid and its
miss is at most $\exp(-2c^2/R_0^2)=\tau$. Thus it suffices to maximize
$C$ on any compact set containing a feasible rate for each long task.

\subsection{Quantitative localization at shorter lengths}

The following continuity bounds will be used to round rates and levels.
With length $n$ fixed let $J_n=2nH^n$. Then
\begin{align*}
 |R_{(n,\alpha)}(x)-R_{(n,\alpha)}(y)|&\le J_n|x-y|,\\
 |R_{(n,\alpha)}(x)-R_{(n,\alpha')}(x)|&\le 2H^n|\alpha-\alpha'|.
\end{align*}
Indeed the null and signal report laws change in total variation by
at most $n|x-y|$ and $nH|x-y|$, respectively. The first estimate follows
by transferring a reader and accounting for the level shift at slope at
most $H^n$. That bound holds for both raw and reported power curves,
giving the second estimate as well.

For $2\le n<n_0$ evaluate losses at each deterministic frontier knot
in $I$ and each whole binomial upper tail at that knot, taking its null
probability as the level. Let $d_1$ be the least strictly positive such
loss. At each of these lengths collect the two intervals
$[0,a^n]$, $[1-(1-b)^n,1]$ and the distinct exact knot-tail levels
strictly between them, each as a singleton. Let $d_0$ be the smallest
distance between two different components at the same length, minimized
over these lengths. Set either empty minimum to 1. These are fixed
finite computations for the pair.

Let $q_{\min}=\min_i Q(i)$ and choose
\begin{align*}
 r&=\min\left\{\frac{b-a}{8},\frac{\tau}{8J_N},
 \frac{d_0}{4(n_0+1)},
 \frac{d_1}{4[J_{n_0}+2H^{n_0}(n_0+1)+1]}\right\},\\
 A&=\tau/H^N,\qquad
 c_0=\min\{1,a(H-H_2),(1-b)(L_2-L),e^g-1,e^{sg-R_0}-1\}.
\end{align*}
Our sufficient pairwise tolerance is
\begin{equation}\label{reuse:inverse}
 \epsilon_0(\tau)=
 \min\left\{\tau/2,\rho/8,d_1/4,
 \frac{c_0}{4}(q_{\min}L)^N A r^{n_0+1}\right\}.
\end{equation}
Assume henceforth that $E_2\le\epsilon\le\epsilon_0(\tau)$.
For $n\le N$ keep only $A\le\alpha\le1-\tau$. At smaller levels
the raw power is at most $H^n\alpha\le\tau$, and at larger levels
constant rejection probability $\alpha$ suffices.

A useful bound follows by transferring rejection probability between
two raw words. Suppose the word of lower ratio rejects and the word of
higher ratio accepts, each with probability at least $v$, under the
induced raw test. If the larger product divided by the smaller is at
least $e^\eta$, shifting null rejection mass $q_{\min}^n v$ to the
higher word improves power at the same size by at least
\begin{equation}\label{reuse:transfer}
                      (q_{\min}L)^n v(e^\eta-1).
\end{equation}
The factor $L^n$ bounds the smaller ratio below. We apply this to the
optimal count reader, so the improvement bounds $R_h(x)$ below.

\paragraph{Lengths from $n_0$ to $N$.}
If $a+r\le x\le b-r$, some middle letter gives a hit with probability
at least $r$ and some middle letter gives a miss with probability at
least $r$. Indeed the respective null masses on the middle classes are
$x-a$ and $b-x$. There are adjacent counts $k,k-1$ with rejection at
$k$ and acceptance at $k-1$ both at least $A$. For an interior boundary
count $j$ used with probability $\gamma$, take $k=j$ if $\gamma\ge1/2$
and $k=j+1$ otherwise. Both probabilities are then at least $1/2$.
At $j=n$ take $k=n$, since $\gamma\ge\alpha$. At $j=0$ take $k=1$,
since $1-\gamma\ge1-\alpha$. A whole tail already has the desired pair.

Start with words of $k$ and $k-1$ top letters, respectively, filling the
remaining positions with bottom letters. If $k\ge s$, replace $s$ top
hits of the first word by middle hits. Its ratio falls below that of the
second word by a factor at least $e^{sg-R_0}$. If $n-k+1\ge s$, one may
instead replace $s$ bottom misses of the second word by middle misses,
raising its ratio above the first by at least that factor. At least one
case holds. The required report pattern has probability at least $r^s$.
Equation~\eqref{reuse:transfer} with $v=Ar^s$ contradicts feasibility
by \eqref{reuse:inverse}. Thus the feasible rates lie within $r$ of the
two endpoints.

\paragraph{Length one.}
On each affine piece of $U$ in $I$, the derivatives of $U(x)/x$ and
$(1-U(x))/(1-x)$ are at most $-a(H-H_2)$ and $-(1-b)(L_2-L)$,
respectively. For instance $U(x)-xU'(x)\ge a(H-H_2)$ by summing the
slope excess on the top class. On the bottom class the analogous
bound is $(1-x)U'(x)-(1-U(x))\ge(1-b)(L_2-L)$. The two chord formulas
for the one-bit power therefore give
\[
 R_{(1,\alpha)}(x)\ge
 c_0\min(\alpha,1-\alpha)\,|x-\min(b,\max(a,\alpha))|.
\]
All feasible rates are within $r$ of that point.

\paragraph{Lengths from 2 to $n_0-1$.}
Suppose an interior boundary count $j$ has
$\min(\gamma,1-\gamma)\ge r$. Compare the word with $j$ top and $n-j$
bottom letters with one obtained by changing one top hit to a middle
hit or one bottom miss to a middle miss. At least one of these changes
has transition probability at least $(b-a)/2$ since the two middle
masses sum to $b-a$. At the common count one word has a higher ratio,
so \eqref{reuse:transfer} applies with $v=r(b-a)/2$ and $\eta=g$, exceeding the tolerance.

For $j=n$ and $\gamma\le1-r$, if $x\ge a+r$ compare the all-top word
with one containing a single middle hit. The former accepts with probability
at least $r$, and the latter rejects with probability at least
$\gamma r\ge Ar$. This contradicts \eqref{reuse:inverse} by the same
transfer. Thus $x$ must lie within $r$ of $a$ and
$\alpha\le x^n\le a^n+nr$. For $j=0$ and $\gamma\ge r$ compare the
all-bottom word with one middle miss. The same reasoning gives a rate
within $r$ of $b$ and $\alpha\ge1-(1-b)^n-nr$.

All remaining count rules are within $r$ pointwise of a whole tail
$k\in\{1,\ldots,n\}$, by rounding the boundary probability. If $x$
lies at distance at least $r$ from every frontier knot, the class being
split has both transition probabilities at least $r$. For $k\ge2$ a
word entirely of that class can give $k$ hits while a word with one
letter replaced by a higher letter can give $k-1$. For $k=1$ the constant
word can give zero hits while one with a lower letter can give one.
Each specified pattern has probability at least $r^n$, and the prescribed
decision on it has probability at least $1-r$. Equation~\eqref{reuse:transfer}
with $v=r^n/2$ and $\eta=g$ again contradicts feasibility.

Round $x$ to a knot within $r$ and use the whole-tail level there.
The level changes by at most $(n+1)r$ by the count rounding and product
total variation. By continuity the new loss is at most
\[
 \epsilon+[J_{n_0}+2H^{n_0}(n_0+1)]r<d_1,
\]
so the rounded combination is exact. Including the endpoint cases, no
two rounded levels for the same task can belong to different components
because $2(n_0+1)r<d_0$. Theorem~\ref{reuse:exact} now puts all feasible
rates within $r$ of one point or within $r$ of the pair $\{a,b\}$.

\subsection{Combining the two ranges}

For each retained short task let $S_h=\{x\in I:R_h(x)\le\epsilon\}$.
The sets are nonempty, compact and pairwise intersecting. Each has
diameter at most $2r$ or lies in the two endpoint neighborhoods and
meets both. Choose as $S$ a set of diameter at most $2r$ if one exists,
otherwise any of these sets. If there are none take $S=I$. In the first
case pairwise intersection puts each point of $S$ within $2r$ of a
feasible rate for every retained short task. In the second case use
the neighborhood of the same endpoint in each set. Hence the short-task
loss everywhere in $S$ is at most $\epsilon+2J_Nr\le\tau$.

Maximize $C(x)$ on $S$. Each long task has a feasible witness in $S$
by pairwise or singleton feasibility. The long-task argument therefore
gives loss at most $\tau$ for the maximizer on every task. This proves
the promised implication. Finally $u^2=O_{P,Q}(\log(1/\tau))$, so
$\rho$ is bounded below by a positive constant times a fixed power of
$\tau$. Equation~\eqref{reuse:cutoff} allows
$N=O_{P,Q}(\log(1/\tau))$. Consequently $A,r,(q_{\min}L)^N$ also
have such lower bounds. Thus $\epsilon_0(\tau)\ge c'\tau^\beta$
for some $c',\beta>0$ depending only on $P,Q$. Invert this inequality
for small $E_2$ and use $E\le1$ for the remaining range. This completes
the proof of Theorem~\ref{reuse:holder}.

\section{Counterexamples to unchanged and linear tolerances}\label{reuse:limits}

\subsection{A three-task optimum}

For the first pair in Proposition~\ref{reuse:counter}, the frontier is
$p=x+.2$ on $[.2,.6]$. In task order call the losses $R_A,R_B,R_C$.
The one-trial losses at $\alpha=1/3,1/2$ are given by
\[
 R_{(1,\alpha)}(x)=
 \begin{cases}
 .2(\alpha-x)/(1-x),&x\le\alpha,\\
 .2(x-\alpha)/x,&x\ge\alpha.
 \end{cases}
\]
For $C$, raw power is $.64$ by either exact cut. The reader rejects on
two hits and uses probability $(.36-x^2)/(2x(1-x))$ on one hit. Thus
\[
 R_C(x)=\frac{.48(x-.2)(.6-x)}{x(1-x)}
       =.48\left(1-\frac{.12}{x}-\frac{.32}{1-x}\right).
\]
The pairs $AC,AB,BC$ meet tolerance $1/30$ at $.2,.4,.6$ respectively.
The inequalities for $A$ and $B$ together force $.4$ at this tolerance,
so $E_2=1/30$.

The larger one-trial loss equals $R_B$ up to $.4$ and $R_A$ thereafter.
Equating it to $R_C$ gives $700x^2-710x+144=0$ on the left and
$525x^2-220x-17=0$ on the right, with the respective roots in range
$x_*=(71-\sqrt{1009})/140$ and $17/35$. Between these roots $R_C$
is at least the smaller endpoint value by concavity. Outside them the
larger one-trial loss increases as one moves away. Comparing
$R_B(x_*)$ with $R_A(17/35)=16/255$ proves the claimed minimum.

\subsection{A fixed pair with unbounded relative inflation}

Use logarithms to base two in this subsection. For the second pair of
Proposition~\ref{reuse:counter}, $p=x+.9$ on $[.0005,.0995]$.
Let $\mu_z^n=\operatorname{Ber}(z)^{\otimes n}$, so the reported null
law is $\mu_x^n$ and the reported signal law is $\mu_p^n$. Write
$D_2(t\Vert z)$ for one-step binary divergence in bits. For integers
$M\ge100000$ put $\epsilon=2^{-381M}$ and take
\[
 A=(400000M,2^{-1440000M}),\qquad
 B=(100M,1/2),\qquad C=(244M,\epsilon).
\]
The absolute value of every one-step log ratio used below is at most
11 bits, since the parameters and their complements lie in
$[.0005,.9995]$. Under $\mu_t^n$ a specified one-sided deviation of
$\log_2(d\mu_t^n/d\mu_z^n)$ from its mean $nD_2(t\Vert z)$ by
$22\sqrt n$ or more thus has probability at most $1/4$ by Chebyshev's
inequality.

\paragraph{Pairwise witnesses.}
Take $x=.05,.0005,.0995$ for $AB,AC,BC$ respectively. For $A$ at
both witnesses reject when the hit fraction is at least $p-.02$.
Here $D_2(p-.02\Vert x)>3.6$, giving size at most $2^{-3.6n}$ by the
binomial Chernoff bound and miss at most $\exp(-.0008n)<\epsilon$ by
Hoeffding's inequality. For $B$ at its witnesses $D_2(x\Vert p)>3.82$.
Accept when $\log_2(d\mu_x^n/d\mu_p^n)\ge3.81n$. Since $22\sqrt n\le.01n$,
size is at most $1/4$ while miss is at most $2^{-3.81n}=\epsilon$.
For $C$ at each endpoint, the likelihood test with threshold one
has each error bounded by
\[
 \bigl(\sqrt{xp}+\sqrt{(1-x)(1-p)}\bigr)^n
 < .338^{244M}<\epsilon .
\]
Indeed the sum of its errors is the total common mass, bounded above by
the affinity. Each task therefore has raw miss at most $\epsilon$, and
$E_2\le\epsilon$.

\paragraph{Lower bounds covering every canonical rate.}
For $x\in[.084,.0995]$ one has $D_2(p\Vert x)<3.40$. On the event where
$\log_2(d\mu_p^n/d\mu_x^n)\le3.41n$, task $A$ can reject with signal
probability at most $2^{-.19n}$ by its size constraint. The complement
has signal probability at most $1/4$.

For $x\in[.0005,.016]$ one has $D_2(x\Vert p)<3.40$. Task $B$ must
accept null mass at least $1/2$. At least $1/4$ of the null mass is
accepted where $\log_2(d\mu_x^n/d\mu_p^n)\le3.41n$, giving signal
miss at least $2^{-341M}/4$.

For $x\in[.016,.084]$ put $t=.5+3.2(x-.05)$. Both $D_2(t\Vert x)$
and $D_2(t\Vert p)$ are below $1.39$. At length $244M$ we have
$1.39n+22\sqrt n\le341M$. Under $\mu_t^n$ there is consequently an
event of probability at least $1/2$ where both density ratios relative
to $\mu_x^n$ and $\mu_p^n$ are at most $2^{341M}$. Integrating the
rejection and acceptance probabilities over this event bounds their
sum under the respective null and signal laws below by $2^{-341M}/2$.
The size in $C$ is at most $\epsilon$, so its miss is at least
$2^{-341M}/2-\epsilon\ge2^{-341M}/4$.

Thus some task has reported miss at least $2^{-341M}/4$ for every
writer, by the frontier reduction. Subtracting the corresponding optimal
raw miss gives $E\ge2^{-341M}/4-\epsilon\ge2^{-342M}$.
Since $342/381=114/127$, this excludes the stated exponents.

\paragraph{Exact numerical comparisons.}
Joint convexity bounds each divergence on the indicated intervals by
the larger endpoint value because both parameters are affine. The cases
for $A$ and $B$ correspond by complementation, as do the two ends of the
middle interval for $C$. All required endpoint comparisons can be made
without numerical logarithms. For example, for integers $0<T,X<d$,
$r>0$ and $l=\operatorname{lcm}(d,r)$ put $j=Tl/d$. Then
\[
 D_2(T/d\Vert X/d)<c/r
 \quad\Longleftrightarrow\quad
 T^j(d-T)^{l-j}<2^{cl/r}X^j(d-X)^{l-j}.
\]
The reverse comparison works identically. The replay uses these integer
inequalities and $338^{244}2^{381}<1000^{244}$.

\section{Joint feasibility at threshold ties}\label{ties}
Assume throughout this appendix that $P,Q$ are a common strictly positive simple pair. The argument extends the single-task support and splitting analysis in You, G1, by retaining the same row variables across tasks. For a task of length $n$ abbreviate the raw product masses by $p_v,q_v$ for $v\in\X^n$. Choose a positive Neyman--Pearson threshold $\lambda$ so that the strict upper tail has mass at most $\alpha$ and the weak upper tail has mass at least $\alpha$ under $Q^{\otimes n}$. Such a threshold exists also at the endpoints. Set $a_v=p_v-\lambda q_v$. For an induced test $\psi$ of size at most $\alpha$, subtraction from the optimal power gives
\begin{equation}\label{npidentity}
 V_n^\ast(\alpha)-\sum_vp_v\psi(v)
 =\lambda\left(\alpha-\sum_v q_v\psi(v)\right)
 +\sum_{a_v>0}a_v(1-\psi(v))+\sum_{a_v<0}|a_v|\psi(v).
\end{equation}
Every term is nonnegative. Thus exactness requires size equality and correct decisions on every strict word. In particular a report word reached from two opposite strict signs is impossible. This is the no-straddling condition familiar from deterministic quantization~\cite[Theorem~3.4]{Gupta}. Placing a threshold strictly between any two unequal ratios proves the one-trial assertion in Section~\ref{intro}.

Without ties, join two raw symbols by an edge if substituting one for the other in some single position changes a required decision in some task, keeping all other readings fixed. The two rows of any exact writer must have disjoint supports on edges. Conversely, if two raw words have a common report word, change their coordinates one at a time. Disjointness on edges prevents any change of decision. Hence every proper coloring works, and choosing one supported name per row of any exact stochastic writer gives such a coloring. The common minimum is the chromatic number.

\begin{prop}\label{LP}
For a fixed finite menu and a budget of $k$ names, existence of a common exact stochastic writer for the positive simple pair is decidable by a finite family of linear feasibility problems, including in the presence of ties.
\end{prop}
\begin{proof}
Pool equal one-letter likelihood ratios. The conditional raw distribution within such a class is the same under both laws, so replacing its rows by their conditional average preserves the two report laws for every length. A pooled writer can also be applied directly on the original readings.

If a class has a name used by no other class, assign that class deterministically to this private name. A reader receiving it can independently simulate the old row, restoring the previous experiment. Delete unused names and repeat until each row is either a private singleton or uses only shared names. Once made private a row stays private in this procedure.

Enumerate such support patterns. Discard any in which a report word can receive both strict signs in a task. For a tied raw word having some nonprivate position, fix one such position. Each name it may emit there is also used by a different ratio class. Substituting that class at this position gives a strict sign. The sign must be the same for every substitute sharing that name, since we kept only conflict-free patterns. It forces the same decision regardless of the other emitted names. The tied word's rejection probability is therefore the sum of its chosen row entries for names forcing rejection. If there are two nonprivate positions, their prescriptions agree because the names can occur together. An all-private tied word has its own report word and receives a free probability variable.

For each task equate the sum of the forced and free tie probabilities, weighted by their raw null masses, to $\alpha-\sum_{a_v>0}q_v$. Add the row simplex constraints with zeros off the enumerated supports and unit interval bounds on free probabilities. These are joint linear constraints. Allowing a nominally supported entry to vanish merely removes possible reports. The forced decisions and free probabilities implement any solution, and \eqref{npidentity} proves exactness. The normalization proves necessity for existence.
\end{proof}

The full set of exact writers need not be a finite union of polyhedra. Take $Q$ uniform on $A,B,C,D$, $P=(1,2,5,8)/16$, $n=2$ and $\alpha=11/16$. At threshold $5/16$ exactly $AC,CA$ tie, and ten words are strictly rejected. Give $A$ its own name with probability $u$ and otherwise the shared name $AB$. Give $C$ its own name with probability $v$ and otherwise $CD$. Letters $B,D$ always emit their respective shared names. In the open square, strict signs never conflict. A tied word is forced to reject unless both names are private. Forced rejection has mass $(12-2uv)/16$, giving exactness precisely for $uv\ge1/2$. The curved boundary excludes a finite union of linear projections in the original row variables.

\section{Exact minimax search for a common bit}\label{minimax}
Suppose $\C$ is a polytope. The feasible region defining \eqref{front} is polyhedral. Its upper frontier $U$ is concave, nondecreasing and piecewise affine. A maximizer can be chosen with maximal null rate exactly $x$. If there is slack, mix toward the constant-one channel until the rate is attained. A strict power increase would contradict optimality. If $P\in\C$ every task has power equal to size. Otherwise separation gives a point above the diagonal and mixing gives $U(x)>x$ throughout the interior. For fixed $x$ the increasing count test has nondecreasing power in the signal rate. This proves the reduction in Section~\ref{design}.

\begin{prop}\label{finite}
For a finite menu and algebraic input laws, polytope vertices, levels and benchmark values, the bit minimax problem is solved by evaluating a finite list of algebraic candidates. Use the frontier knots, the changes of boundary count, and intersections of distinct functions $C_h-B_{n_h,\alpha_h}(U(x),x)$ on each resulting interval. Include both endpoints with the conventions below.
\end{prop}
\begin{proof}
Fix an open interval with $p=U(x)=ax+b<1$ and a single randomized boundary count $j$. Let $\gamma$ be its rejection probability and $s_p=\binom{n}{j}p^j(1-p)^{n-j}$. Differentiate the binomial tail plus the randomized mass, first at null rate $x$ with size fixed, then at $p$ with $p'=a$. The tail derivative at rate $t$ above $j$ is $\binom{n}{j}t^j(1-t)^{n-j}(n-j)/(1-t)$. Consequently
\begin{align}
 \gamma'&=-\frac{(1-\gamma)(n-j)}{1-x}-\frac{\gamma j}{x},\nonumber\\
 \frac{B'}{s_p}
   &=\frac{(1-\gamma)(n-j)(a+b-1)}{(1-p)(1-x)}
       -\frac{\gamma jb}{px}.\label{deriv}
\end{align}
Here $a\ge0$, $b\ge0$ and $a+b\ge1$, since the supporting line dominates $U$ at both endpoints. The right side is nondecreasing. The sign of $B'$ can therefore change only from negative to positive. Each power attains its maximum over a closed cell at an endpoint.

On a cell all shifted powers are rational functions. After clearing positive denominators, isolated pairwise crossings subdivide the cell into intervals on which a single task realizes the largest deficit. Identically equal functions need no cut. The worst deficit consequently attains its minimum at a listed point. Binomial tail equations specify the count transitions. Finite linear programming and univariate real root isolation suffice.

At $x=0$ the power is $1-(1-\alpha)(1-U(0))^n$. At $x=1$ it is $\alpha$. For $p=1$ and $x>0$ use $\min(1,\alpha/x^n)$, a nonincreasing function with its transition included. For $p=x$ use $\alpha$. Level one is constant. At level zero all powers vanish for $x>0$, so evaluate $x=0$ separately. For positive levels the formulas extend continuously from each adjacent interval, as follows directly by randomization on the binomial tails. At level zero the special endpoint can only improve a deficit relative to its right limit. This handles coincident branches and singular laws.
\end{proof}

\section{Certificates for the adaptive example}\label{adproof}
For the experiment in Section~\ref{adaptive}, use the elementary bound \eqref{price} at level $\alpha=q^2$, with the analogous one-step formula. At length one take $Q_{.2}$ and multiplier $4/(3+q)$. After division by $Q_{.2}$ the signal ratio is strictly above the multiplier only at $B$, with no equality. Its null mass is $q(1-.02)/2=q^2$ and is maximal there.

At length two take root law $Q_{.75}$ and successor parameters $(.5,1,.2,.2)$ after $(A,B,C,D)$. Write $t_i$ for the successor parameter in row $i$. The following compact check gives strict signs for the multiplier $13.5/(3+q)^2$. Write $u_i(t)=(3+q)P(i)/Q_t(i)$. Its four entries are
\[
 \left(\frac4{1+.1t},\frac4{1-.1t},\frac3{.7+.3t},\frac3{1.3-.3t}\right).
\]
In rows $A,B$ the smallest product $u_i(.75)u_j(t_i)$ over $j=A,B$ is at least $16/(1.075\cdot1.05)>13.5$. The largest over $j=C,D$ is at most $\max\{12/(1.075\cdot.85),12/.925\}<13.5$. In rows $C,D$ all products are at most $12/(.925\cdot.98)<13.5$. Thus the unique decision is rejection on $\{A,B\}^2$. Its size is $q^2$ under every policy. The two strict rules force separation between the three classes $\{A\},\{B\},\{C,D\}$, and recording these classes suffices.

For the modified independent-null test, multiplication gives the quadratic in Section~\ref{adaptive}. Its parenthesized polynomial decreases to $20$ at $t=1$. Maximizing conditional rejection separately in the four rows gives
\[
 \left(\frac{2401}{10000},\frac{13083}{20000},\frac{7882483}{51000000},0\right).
\]
The worst root is $t=1$, giving $3104493/12500000$. These maxima use only the original segment.

\subsection{A matching stochastic writer}
Orient an informative bit with maximal null rate $x$ and signal probability $s>x$. Evaluating the signed difference at $Q_{2/9}$ gives
\[
 P-\frac{9000}{8027}Q_{2/9}
   =\frac1{8027}(0,98,0,-1071),\qquad
 s\le h(x)=\frac{9000x+98}{8027}.
\]
The supporting line can exceed one, so it is used only as an upper bound. Let $x_\ast$ be the root in $(.47062744861185,.47062744861186)$ of
\begin{equation}\label{poly}
 6255000000x^3+788574500x^2-1753046211x-1647086=0 .
\end{equation}
The channel
\begin{equation}\label{channel}
 w=\left(1-z,1,\frac{qz}{3(1-q)},0\right),\qquad
 z=\frac{60(q-x_\ast)}{23q}
\end{equation}
has entries in $[0,1]$ and gives $Q_tw=x_\ast$ for every $t$, $Pw=h(x_\ast)$ by direct substitution.

In a neighborhood of $x_\ast$ the one- and two-trial power bounds are
\[
 F(x)=\alpha h(x)/x,\qquad
 G(x)=h(x)^2+(\alpha-x^2)\frac{h(x)(1-h(x))}{x(1-x)}.
\]
They are attained by \eqref{channel} at $x_\ast$. Setting $p/2-F=p^2-G$ gives \eqref{poly}. Its coefficients have one sign change and the endpoints of the stated interval give opposite signs. The common loss follows by evaluating $p/2-F$ at these rational endpoints.

For $x\ge x_\ast$ the bound $F$ decreases. For $x_0=1-\sqrt{1-\alpha}\le x\le x_\ast$, the boundary count at two trials is one. On this interval $G$ is convex. With $b=h(0)$, $c=h(1)$, it is an affine function plus
\[
 \alpha b(1-b)/x+(1-\alpha)c(c-1)/(1-x).
\]
This convexity holds as far left as $1/8<x_0$, and $G(1/8)<.29<.30<G(x_\ast)$. Thus no such rate improves the second power. For $x<x_0$ the second power is bounded by $1-(1-\alpha)((1-h(x))/(1-x))^2$, increasing to the value at $x_0$ since $c>1$. Matched rates give only $\alpha$. This proves optimality. Enumerating the sixteen subsets of the raw alphabet as hit events, applying Lemma~\ref{count} after orientation, gives the deterministic minimum $49/8725$ at $\{A,B\}$.

\section{Reproducing the aggregate comparison}\label{reproduce}
Let $P_i^\circ,Q_i^\circ$ be the integer counts in Section~\ref{data} with row totals $569072,776316$ respectively. At each length store multiplicities of pairs of products of counts. Start with $(1,1)$ of multiplicity one. Each pair $(a,b)$ at one stage contributes its multiplicity to $(aP_i^\circ,bQ_i^\circ)$ for each of the eight bands at the next stage. Sort by decreasing $a/b$, spend $0.05(776316)^n$ units of null mass allowing a fractional last group, and divide the resulting signal mass by $(569072)^n$. This computes full power exactly.

For a fresh bit the frontier follows the band order $8,2,1,3,4,5,6,7$. By Proposition~\ref{finite} the one-task candidates are all frontier vertices and the roots of $\Pr_{\bit(x)^{\otimes n}}\{\text{count}\ge j\}=.05$ for $1\le j\le n$. For a root bracket $[l,u]$, the power at $l$ is attainable and $B_{n,.05}(U(u),l)$ bounds the optimum at that root because power increases with the signal rate and decreases with the null rate. This is the interval comparison used in You, G6. The supplement gives rational enclosures of width below $10^{-18}$ for all eight fresh maxima.

Write $z=97687/776316$ for the common bit's null rate. Its power is exactly the fresh optimum at length eight, where the maximum total loss occurs. No writer can reduce that loss. To check the separate regret criterion write $B_n(x)=B_{n,.05}(U(x),x)$. The common bit's worst regret lies in $(.01221868403448,.01221868403450)$, at length two. Four ranges exclude improvement.
\begin{enumerate}
\item For $x\le z$, thinning the common bit simulates the frontier bit.
\item On $[z,.14]$ the two-trial boundary count is one, on a single frontier segment. The endpoint bound \eqref{deriv} and $B_2(.14)<B_2(z)$ suffice.
\item On $[.14,.18]$ the seven-trial boundary count is three on that same segment. Even the larger endpoint power has regret greater than $.0176$.
\item For $x\ge .18$, $B_1(x)=.05U(x)/x$ is nonincreasing by concavity. At $.18$ its regret already exceeds $.01349$.
\end{enumerate}
The inequalities are verified by rational arithmetic in the supplement. The reported digits summarize these calculations, conditional on using the two empirical distributions.

\section*{Reproducibility}
The accompanying supplement contains the count rows, standard-library Python programs using rational arithmetic, execution instructions and a record of the finite checks. The primary replay computes the aggregate powers as above. At each recursive step of \eqref{rec} it substitutes $w=zs$. Breakpoints $k$ of the preceding function cut the region $0\le w\le z$ by lines $Lz+Dw=k$ for each ratio $L+Ds$. The objective is affine on each cell. Projecting its vertices and taking the lower convex boundary up to the zero tail gives the next function, since the objective is convex and the feasible set is polyhedral. A second program uses multinomial types and dual prices for the power table. It recovers the early curves by adding supporting lines at candidate breakpoints. These finite calculations check small instances independently of the analytic induction.

The quantitative replay verifies the integer interval calculation in Appendix~\ref{app:band}, the terminal paths, the explicit constants and the numerical inequalities in both counterexamples to approximate service. A separate routine returns an exact frontier writer or an obstructing singleton or pair for a positive rational simple experiment. The replay checks finite certificates. The statements for unbounded lengths follow from the proofs above.

\section*{Disclosure of AI assistance}
ChatGPT 6.3 assisted with proof exploration, construction and checking of examples, literature comparison, computational verification, and preparation and editing of the manuscript. The computational checks concern specified finite instances and inequalities. They do not constitute formal verification or independent human peer review.


\begin{thebibliography}{10}
\small
\bibitem{Blackwell}
D. Blackwell. Equivalent comparisons of experiments.
\emph{Annals of Mathematical Statistics} \textbf{24} (1953), 265--272.
\doi{10.1214/aoms/1177729032}.

\bibitem{Gupta}
R. Gupta. \href{https://web.eecs.umich.edu/~hero/Preprints/thesis_gupta.pdf}{\emph{Quantization Strategies for Low-Power Communications}}.
Ph.D. dissertation, University of Michigan, 2001.

\bibitem{LeCam}
L. Le Cam. Sufficiency and approximate sufficiency.
\emph{Annals of Mathematical Statistics} \textbf{35} (1964), 1419--1455.
\doi{10.1214/aoms/1177700372}.

\bibitem{Deadline}
A. J. Maley. \emph{Dynamical Arithmetic Tensor Geometry: Transmission and Retention under Deadlines}.
Zenodo preprint, December 2026. \doi{10.5281/zenodo.25531834}.

\bibitem{Records}
A. J. Maley. \emph{Retained Records and Retrieval Width in Arithmetic Tensor Geometry}.
Zenodo preprint, December 2026. \doi{10.5281/zenodo.25512114}.

\bibitem{data}
N. Mauritzson, E. Rofors, K. Fissum and H. Perrey.
\emph{Technique for the measurement of intrinsic pulse-shape discrimination for organic scintillators using tagged neutrons}.
Zenodo data set, 2022. \doi{10.5281/zenodo.6611420}.

\bibitem{NP}
J. Neyman and E. S. Pearson. On the problem of the most efficient tests of statistical hypotheses.
\emph{Philosophical Transactions of the Royal Society of London A} \textbf{231} (1933), 289--337.
\doi{10.1098/rsta.1933.0009}.

\bibitem{Renes}
J. M. Renes. Relative submajorization and its use in quantum resource theories.
\emph{Journal of Mathematical Physics} \textbf{57} (2016), 122202.
\doi{10.1063/1.4972295}. \href{https://arxiv.org/abs/1510.03695v2}{arXiv:1510.03695v2}.

\bibitem{Wang}
Z. Wang. Informativeness orders over ambiguous experiments.
\emph{Journal of Economic Theory} \textbf{222} (2024), 105937.
\doi{10.1016/j.jet.2024.105937}.
\href{https://zichangwang.com/files/IOAE-3rd-revision.pdf}{Author's version, Appendix B.2}.

\bibitem{You}
L. You. \emph{When more trials require more information per trial}.
Preprint, 20 December 2026. \href{https://arxiv.org/abs/2612.35536v1}{arXiv:2612.35536v1}. Supplementary text G1--G6.
\end{thebibliography}
\end{document}